\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,booktabs,amsmath,amssymb,amsthm,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage[titles]{tocloft}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,fit,shapes.geometric}
\usepackage{hyperref}

\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\hypersetup{
    colorlinks=true,
    citecolor=citeblue,
    linkcolor=black,
    urlcolor=urlgreen,
    bookmarksnumbered=true,
    pdflang=en,
    pdftitle={Moufang geometry VIII: Relations on signed Arf spheres},
    pdfauthor={T. Banica and S. Pineda Montoya}
}

\definecolor{plane}{RGB}{30,94,149}
\definecolor{capset}{RGB}{178,63,61}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{defn}[thm]{Definition}
\newtheorem{question}[thm]{Question}
\newtheorem*{theoremA}{Theorem A}
\newtheorem*{theoremB}{Theorem B}
\newtheorem*{theoremC}{Theorem C}
\newtheorem*{theoremD}{Theorem D}
\newtheorem*{theoremE}{Theorem E}
\newtheorem*{theoremF}{Theorem F}
\ifdefined\pdfinfoomitdate
    \pdftrailerid{}
\fi

\title{Moufang geometry\\VIII: Relations on signed Arf spheres}
\author{T. Banica and S. Pineda Montoya}
\date{}

\begin{document}

\maketitle

\begin{abstract}
We use associator signs $\varepsilon$ to define signed Arf spheres $X_{S,\varepsilon}$ for numerical Arf semigroups $S$. The octonions give $7$ ordinary sections and $7$ twisted ones. Failure of the 4-sign condition gives new relations in all odd degrees from $5$ on. We classify coordinate ranks and prove that matrices of size $4$ separate the real octonionic algebra. For complex coordinates the forbidden words span the kernel of passage to the compact sphere. Ordinary matrices separate the abstract algebra. For the octonions we count new relations by charge and prove that none arise in even degree.
\end{abstract}

\begin{figure}[!b]
\footnotesize
\raggedright
\rule{.28\textwidth}{.4pt}\par
\vspace{2pt}
\textit{2020 Mathematics Subject Classification.} 46L67 (20N05, 20M14).\\
\textit{Key words.} Arf semigroup, Moufang loop, signed sphere, matrix representation.
\end{figure}

\begingroup
\color{linkred}
\hypersetup{linkcolor=linkred}
\setlength{\cftbeforesecskip}{0pt}
\addtolength{\baselineskip}{1pt}
\tableofcontents
\endgroup

\setlength{\parskip}{2.6pt}
\section*{Introduction}
\phantomsection\addcontentsline{toc}{section}{Introduction}

On an Arf sphere we can exchange the $2$ ends of $z_i z_j^*z_k$ \cite{curve,split}. What happens if we allow a sign? We put
$$\sum_i z_i z_i^*=\sum_i z_i^*z_i=1,\qquad z_i z_j^*z_k=\varepsilon_{ijk}z_k z_j^*z_i$$
where $I$ is a finite label set and $\varepsilon:I^3\to\{\pm1\}$ is symmetric and equal to $1$ on repetitions.

The $16$ signed octonion units form a Moufang loop, with a unit, bijective left and right translations and the identity
$$(xy)(zx)=(x(yz))x$$
for all $x,y,z$. For the imaginary units indexed by $I=\mathbb F_2^3-\{0\}$ we have~\cite{am}
$$(e_i e_j)e_k=\varepsilon_{ijk}e_i(e_j e_k),\qquad \varepsilon_{ijk}=(-1)^{\det(i,j,k)}$$
so $3$ distinct labels give $+1$ precisely when they form a Fano line $\{i,j,i+j\}$.

For longer words take a numerical Arf semigroup $S\subset\mathbb N_0$ as for a curve branch. Read $z_i,z_i^*$ as steps up and down from an initial height $0$. Match steps with the same label, direction and lower endpoint. Matched strands may cross if their lower endpoints coincide or differ by an integer outside $S$.

Write the matching as exchanges of the ends of consecutive triples. Equate the words up to the product of the successive signs, using every such expression. This defines the sphere $X_{S,\varepsilon}$. What remains of $S$ when we put $z_i=z_i^*$?

\begin{samepage}
\begin{theoremA} For every $S$, making the coordinates of $X_{S,\varepsilon}$ self-adjoint gives the real sphere
$$\sum_i x_i^2=1,\qquad x_i x_j x_k=\varepsilon_{ijk}x_k x_j x_i$$
with no further relations required. For the octonionic sign the compact complex sphere is
$$X_{S,\det}=\bigcup_L X_S[L]\ \cup\ \bigcup_L\bar X_S[I-L]$$
where $L$ runs through the $7$ Fano lines. Each line carries an ordinary Arf sphere and each complement carries the twisted one. In each section we set the remaining coordinates equal to zero.
\end{theoremA}
\end{samepage}

The real decomposition and its $112$ quintic relations were obtained in part VI (Theorems 3.3 and 7.1, Proposition 7.2). Here we retain the directions of the steps. Even on a line, this gives different complex spheres as $S$ varies.

The ordinary half-commutation rule \cite{BG} holds on a line. On its complement the sign is negative for every triple of distinct labels \cite{twist}. Every irreducible representation factors through one of these sections. How large must matrices be to use all $7$ coordinates at once?

For an arbitrary finite label set $I$ and sign $\varepsilon$, call $\{i,j,k,l\}$ a bad set if
$$\varepsilon_{ijk}\varepsilon_{ijl}\varepsilon_{ikl}\varepsilon_{jkl}=-1$$
and call a nonempty set $T$ admissible if it contains no bad set.

For example let $u,v,w$ form a basis of $\mathbb F_2^3$. Consider
$$T=\{u,v,w,u+v+w\},\qquad T'=\{u,v,w,u+v\}$$
In $T$ all $4$ triples have sign $-1$. In $T'$ just one triple is a line, so the product of the signs is $-1$. Thus $T$ is admissible and $T'$ is bad. The obstruction depends on all $4$ signs together.

Every set of $3$ labels is admissible. The signs still affect the size of the matrices. For instance, $3$ nonzero scalars cannot realize a negative triple, whereas $3$ pairwise anticommuting Pauli matrices, scaled by $1/\sqrt3$, realize it.

Each admissible $T$ contributes a matrix size $c(T)$. Choose $p\in T$ and put
$$c(T)=2^h,\qquad 2h=\operatorname{rank}_{\mathbb F_2}\left(\frac{1-\varepsilon_{ipj}}2\right)_{i,j\in T}$$
where the rank is independent of $p$. A matrix $*$-point of size $d$ is a solution of all the defining relations in $M_d(\mathbb C)$ with the usual adjoint.

\begin{samepage}
\begin{theoremB} For a matrix $*$-point $Z=(Z_i)_{i\in I}$ of size $d$ the possible dimensions and coordinate ranks are exactly
$$\big(d,(\operatorname{rank}Z_i)_{i\in I}\big)=\sum_{j=1}^k c(T_j)(1,\mathbf 1_{T_j})\qquad(k\ge1)$$
where $\mathbf 1_T$ is the indicator of $T$ and the admissible sets $T_j$ can repeat. The least dimension for a prescribed nonempty support $U$ is
$$d_{\min}(U)=\min_{U=\bigsqcup_j T_j}\sum_j c(T_j)$$
with the minimum taken over partitions into admissible sets.
\end{theoremB}
\end{samepage}

For the octonions $d_{\min}(I)=3$. A line has cost $1$ and its complement has cost $2$. We also determine the joint spectra of the coordinate moduli, allowing singular matrices.

Can finite matrices distinguish any $2$ elements of the sphere algebra? The answer depends on the first $2$ positive integers in $S$, just as for the ordinary sphere \cite{curve}.

\begin{samepage}
\begin{theoremC} Let $N=\#I\ge2$ and $m=\min(S-\{0\})$. For the family of all matrix $*$-representations $\pi$ of $C(X_{S,\varepsilon})$ we have
$$\bigcap_\pi\ker\pi=\{0\}\quad\Longleftrightarrow\quad m+1\in S$$
whereas the intersection meets the coordinate polynomial algebra inside $C(X_{S,\varepsilon})$ only at zero, for every $S$.
\end{theoremC}
\end{samepage}

Let $\mathcal A_{S,\varepsilon}$ be the abstract $*$-algebra of these relations. Some of its nonzero elements can vanish in every bounded $*$-representation. What generates the ideal
$$K=\ker\big(\mathcal A_{S,\varepsilon}\to C(X_{S,\varepsilon})\big)$$
of all such polynomials? Call a word forbidden if its labels contain a bad set. On the real sphere the forbidden words of length $5$ generate the corresponding ideal. For complex coordinates even $S=\mathbb N_0$ gives a different answer.

\begin{samepage}
\begin{theoremD} Let $K_n$ be the two-sided ideal generated by the elements of $K$ of degree at most $n$. If a bad set exists, then
$$K_{2r}\subsetneq K_{2r+1}\qquad(r\ge2)$$
so $K$ is not finitely generated. For the octonions put $V_n^+=\operatorname{span}\{z_{i_1}\ldots z_{i_n}\}$. The formula
$$\dim\frac{(K\cap V_{2r+1}^+)+K_{2r}}{K_{2r}}=672(2^{r-1}-1)\qquad(r\ge2)$$
counts the independent new relations in the $z_i$ alone.
\end{theoremD}
\end{samepage}

For a bad set $\{a,b,c,p\}$ the first examples are
$$z_a z_p z_b z_p z_c,\qquad z_a z_p z_b z_p^3 z_c,\qquad z_a z_p^3 z_b z_p z_c$$
in degrees $5$ and $7$. What changes when we allow adjoints?

For the octonions a nonzero forbidden word has the same label $p$ in all odd or all even positions. Mark the steps with labels different from $p$. The height of a step is its lower endpoint, and the gaps are the integers in $\mathbb N_0-S$.

\begin{samepage}
\begin{theoremE} For the octonionic sign $K$ has a basis of forbidden walks with marked steps. Neighboring marks may exchange at equal heights or at heights differing by a gap of $S$. We have $K_{2r}=K_{2r-1}$ for $r\ge1$. With $F_n$ the span of words of length at most $n$,
$$
\dim(K\cap F_5)=\begin{cases}
16352 & S=\mathbb N_0,\\
13664 & S\ne\mathbb N_0
\end{cases}
$$
so degree $5$ detects the first gap. The number of new relations in degree $7$ determines $S\cap\{1,2,3\}$.
\end{theoremE}
\end{samepage}

What if we allow matrix representations which need not preserve the adjoint? On the real octonionic sphere ordinary matrices of size $4$ detect every nonzero element of the abstract algebra. Requiring self-adjoint matrices loses $112$ independent polynomials already in degree $5$.

For complex coordinates write $J$ for the span of the forbidden words and $R$ for the intersection of the kernels of restriction to the maximal admissible sections. We use ordinary representations of the abstract algebra, allowing independent matrices for $z_i,z_i^*$.

\begin{samepage}
\begin{theoremF} For every $S$ and every sign $\varepsilon$ we have
$$J=R=K,\qquad \bigcap_{d\ge1}\ \bigcap_{\rho:\mathcal A_{S,\varepsilon}\to M_d(\mathbb C)}\ker\rho=\{0\}$$
where $\rho$ ranges over ordinary representations. Thus the marked walks in Theorem E describe the whole kernel of passage to the compact sphere in the octonionic case.
\end{theoremF}
\end{samepage}

The paper is organized as follows. Sections 1 and 2 introduce the signed relations and study the real quotient. Sections 3-5 describe the compact sphere, the ranks of its matrix points and the role of the first blowup. Section 6 treats the new relations in odd degrees. Sections 7 and 8 use marked walks to count relations by charge. Section 9 compares the $3$ ideals. Sections 10 and 11 prove the equality and the separation results. Section 12 describes the computational checks.

\medskip
\noindent{\em Acknowledgements.} OpenAI ChatGPT and Codex assisted with the mathematical exploration, the proofs, the computer programs and the preparation of the manuscript. Anthropic Claude helped with the reports, sometimes leading to new theorems. We are very grateful to both.

\section{Crossings and signs}

Following Arf \cite{arf} and Lipman \cite{lip}, we associate a semigroup to a curve branch. For a branch with local ring $R$ and a parameter in the normalization, the orders of the elements of the Arf closure of $R$ give a set $S\subset\mathbb N_0$. The successive differences are the multiplicities under blowup \cite{curve}. The relevant closure property is the Arf rule for numerical semigroups, in the terminology of Rosales, Garc\'ia-S\'anchez, Garc\'ia-Garc\'ia and Branco \cite{rl}.

\begin{samepage}
\begin{defn} A numerical Arf semigroup is a cofinite subset $S\subset\mathbb N_0$ containing $0$ and satisfying
$$a+b-c\in S\qquad (a,b,c\in S,\ a,b\geq c)$$
We write $G=\mathbb N_0-S$ for its set of gaps.
\end{defn}
\end{samepage}

Taking $c=0$ gives additivity. For instance the smooth branch gives $\mathbb N_0$, while the cusp with parameters $t^2,t^3$ gives $\{0,2,3,\ldots\}$. The cusp has just one gap, namely $1$.

Take a finite set $I$ of $N\geq 1$ labels. Write $z_i^+=z_i$ and $z_i^-=z_i^*$, with the superscripts read as $1,-1$ when taking sums. A word and its walk are given by
$$w=z_{i_1}^{e_1}\ldots z_{i_n}^{e_n},\qquad s_0=0,\quad s_j=e_1+\ldots+e_j,\quad h_j=\min(s_{j-1},s_j)$$
Thus $h_j$ is the lower endpoint of the edge used at time $j$, in either direction. A matching $\sigma$ from $w$ to $w'$ sends position $j$ to position $\sigma(j)$.

\begin{samepage}
\begin{defn} An Arf matching preserves label, direction and height. In addition we require
$$|h_j-h_k|\in\{0\}\cup G$$
whenever $j<k$ and $\sigma(j)>\sigma(k)$.
\end{defn}
\end{samepage}

For the cusp this permits crossings at equal or consecutive heights. For the smooth branch only crossings at equal heights are allowed. The starting vertex of a step is determined by its direction and height. Its parity is the parity of $j-1$. Thus an Arf matching preserves the $2$ lists of odd and even positions \cite{split}. A permutation with this property is a product of the transpositions $(j,j+2)$, which are the neighboring exchanges within the $2$ lists.

We fix a symmetric function $\varepsilon:I^3\to\{1,-1\}$, equal to $1$ on repetitions. In the case of a Moufang loop and a proper central subgroup, take the nonidentity cosets for $I$. For lifts $a,b,c$ of $i,j,k$ take
$$\varepsilon_{ijk}=\begin{cases}1 &(ab)c=a(bc),\\ -1 &(ab)c\ne a(bc)\end{cases}$$
according to the $2$ bracketings. Changing a central factor does not affect the test. By Moufang's theorem \cite{M}, any associating triple generates a group. Thus association in one order implies association in every order. Repetitions give the positive sign since any $2$ elements generate a group. For the octonions the sign comes from comparing brackets in the product of the units, as in Albuquerque and Majid \cite{am}. The coordinate algebras themselves are associative. In the absence of signs, reversing the outer letters of a product of length $3$ is the half-commutation relation studied by Bichon and Dubois-Violette \cite{bdv}.

\begin{samepage}
\begin{defn}\label{signed} A lift of $\sigma$ is any expression for its permutation as a sequence of exchanges $(j,j+2)$. At each exchange multiply the sign by $\varepsilon_{abc}$, where $a,b,c$ are the current labels at $j,j+1,j+2$. Write $\eta$ for the product. The algebra $\mathcal A_{S,\varepsilon}$ has the sphere relations
$$\sum_{i\in I}z_i z_i^*=\sum_{i\in I}z_i^*z_i=1$$
and the relations $w=\eta w'$ for every lift of every Arf matching. We denote its universal $C^*$-algebra by $C(X_{S,\varepsilon})$.
\end{defn}
\end{samepage}

The intermediate permutations only compute a sign. They need not give Arf matchings. All lifts of the identity are included. Thus if $2$ ways of computing a sign disagree, the initial word is zero. The convention includes the case in which $G$ is empty.

Reversing the words and changing every direction reverses the walks, up to translation. Reflecting the exchanges preserves their signs. Thus the relations are stable under the involution. Each generator is a contraction in a bounded representation, and setting one coordinate equal to $1$ and the others to $0$ gives a character. This proves existence of the universal completion.

\begin{samepage}
\begin{prop}\label{limits} For $\varepsilon=1$ we get the ordinary Arf sphere $X_S$ of \cite{curve}. For general $\varepsilon$ the quotient by $z_i=z_i^*$ has the presentation
$$H_\varepsilon=\mathbb C\langle x_i=x_i^*\mid \textstyle\sum_i x_i^2=1,\quad x_i x_j x_k=\varepsilon_{ijk}x_k x_j x_i\rangle$$
both algebraically and, after universal completion, for compact spheres.
\end{prop}
\end{samepage}

\begin{proof} The first assertion is immediate. The $3$ steps $+-+$ have the same height, so that we can exchange their ends. This gives
$$z_i z_j^*z_k=\varepsilon_{ijk}z_k z_j^*z_i$$
Upon making the coordinates self-adjoint we obtain the indicated cubic. Conversely, in $H_\varepsilon$ each exchange in a lift is an application of that cubic. This proves both assertions about the quotient.
\end{proof}

For example, when $1\in G$ we can interchange the trips $+-$ and $-+$. The words obtained by forgetting directions are related by
$$ijkl\to kjil\to klij,\qquad ijkl\to ilkj\to klij$$
The ratio of the $2$ signs is
$$q(i,j,k,l)= \varepsilon_{ijk}\varepsilon_{ijl}\varepsilon_{ikl}\varepsilon_{jkl}$$
Even if $1\notin G$, following one of these paths and returning along the other gives a lift of the identity. The same computation works for any choice of the $4$ directions.

\begin{samepage}
\begin{lem}\label{splitzero} Let $i,k$ occur at $2$ odd positions of $w$ and $j,l$ at $2$ even positions. Then
$$q(i,j,k,l)=-1\quad\Longrightarrow\quad w=0$$
both in $\mathcal A_{S,\varepsilon}$ and in $H_\varepsilon$.
\end{lem}
\end{samepage}

\begin{proof} By a parity preserving permutation move these $4$ occurrences to the first $4$ slots. Perform the loop just described and retrace the permutation. The initial and final signs cancel and the loop costs $-1$. The identity matching now gives $w=-w$. Use Proposition~\ref{limits} for the real quotient.
\end{proof}

We call $T\subset I$ admissible when $q=1$ on $T^4$. A word is forbidden when its support, the set of its labels, is not admissible. For example a forbidden word of length $4$ is already zero. With $5$ letters the split between the $2$ parities can be $3+1$ on a bad set. This is the first case to be examined.

In the terminology of Seidel \cite{S}, the negative triples in an admissible set form a two-graph. Each $4$-set contains an even number of them. Fixing $p$ gives the graph with edges $ij$ for which $b_{ij}=\varepsilon_{ipj}=-1$. It has $p$ isolated. Changing $p$ switches the graph, since the new signs at $p'$ are $b_{ij}b_{ip'}b_{jp'}$.

The triples can be read back from any one of these graphs. In fact
$$\varepsilon_{ijk}=b_{ij}b_{jk}b_{ki}$$
by $q(i,j,k,p)=1$. Thus a triple is negative exactly when it spans $1$ or $3$ edges. Switching across a cut changes an even number of its pairs.

\section{Ordinary matrix points of the real sphere}

An ordinary matrix point of $H_\varepsilon$ is a unital complex algebra homomorphism to a matrix algebra. We do not require it to preserve the involution. The off-diagonal model of Bichon \cite{bi} then has $2$ independent families of coefficients. Compare the matrix models for subspaces of the free complex sphere in \cite{bb} and their use for ordinary Arf spheres in \cite{split}.

Write $A,B$ for the sets of labels appearing at odd and even positions of a word. We say that the pair passes the split test when
$$q(i,k,j,l)=1\qquad(i,k\in A,\ j,l\in B)$$
Call a pair extendible if it is contained componentwise in a pair passing this test and having nonempty intersection.

\begin{samepage}
\begin{lem}\label{gamma} For a fixed $p\in I$ there are self-adjoint matrix involutions $\Gamma_i$, with $\Gamma_p=1$, satisfying
$$\Gamma_i\Gamma_j=b_{ij}\Gamma_j\Gamma_i,\qquad b_{ij}=\varepsilon_{ipj}$$
If $q(i,j,k,p)=1$, their triple product reverses with sign $\varepsilon_{ijk}$.
\end{lem}
\end{samepage}

\begin{proof} Order the labels other than $p$ and use a copy of $\mathbb C^2$ for each. With subscripts indicating the tensor factor, put
$$
X=\begin{pmatrix}0&1\\1&0\end{pmatrix},\qquad Z=\begin{pmatrix}1&0\\0&-1\end{pmatrix},\qquad
 \Gamma_i=X_i\prod_{j<i,\ b_{ij}=-1} Z_j\quad(i\ne p)
$$
The rule follows from $XZ=-ZX$. The cost of reversing a triple is $b_{ij}b_{ik}b_{jk}=\varepsilon_{ijk}q(i,j,k,p)$.
\end{proof}

We use the same matrices in the $2$ off-diagonal entries. The coefficients in these entries need not have the same support.

\begin{samepage}
\begin{thm}\label{realmodel} For $A,B$ passing the split test choose $p\in A\cap B$. The family
$$
x_i\to
 \begin{pmatrix}0&a_i\Gamma_i\\ b_i\Gamma_i&0\end{pmatrix},
 \qquad
 \sum_i a_i b_i=1,\quad a_i=0\ (i\notin A),\quad b_i=0\ (i\notin B)
$$
separates $H_\varepsilon$ as the sets and coefficients vary. At each fixed length a basis of the span of the words is obtained by sorting the odd and the even slots independently and retaining precisely the extendible pairs of supports.
\end{thm}
\end{samepage}

\begin{proof} The squares sum to $1$. In the top right corner of a cubic the only test is on $i,k\in A$ and $j\in B$. Since $p\in B$, the sign in Lemma~\ref{gamma} is correct. The bottom left corner uses $p\in A$.

We may sort the $2$ lists up to a sign by the cubics. If a pair is not extendible, multiply the word on the right by $\sum_i x_i^2$. Every summand fails the split test and vanishes by Lemma~\ref{splitzero}. This proves spanning.

Fix a sorted word with extendible supports, and a pair $A,B$ witnessing this. In the first block row the value is
$$a_{i_1}b_{i_2}a_{i_3}\ldots \ \Gamma_{i_1}\Gamma_{i_2}\Gamma_{i_3}\ldots$$
in the block prescribed by the parity of the length. The scalar monomial determines the $2$ sorted lists. Its matrix coefficient is invertible. A relation at this length vanishing on $\sum a_i b_i=1$ also vanishes when the sum is nonzero, by scaling the $a_i$. This is a dense set in the space of allowed coefficients. Comparison of monomials proves independence.

For a polynomial of mixed lengths use $x_i\to-x_i$ to separate the $2$ parities. The family is stable under this change. Within one parity bring all terms to a common length by the sphere relation. The preceding argument proves faithfulness.
\end{proof}

For the octonions put $V=\mathbb F_2^3$, $I=V-\{0\}$. Expansion of the determinant gives
$$q(a,b,c,p)=(-1)^{\det(a+p,b+p,c+p)}$$
Thus admissibility means containment in an affine plane. The planes through $0$ give the Fano lines on deleting $0$, and their translates give the complements of the lines.

\begin{samepage}
\begin{lem}\label{fans} For the octonions the maximal pairs passing the split test are
$$(T,T),\qquad (I,\{p\}),\qquad (\{p\},I)$$
where $T$ ranges over the $14$ maximal admissible sets and $p$ over the $7$ labels. In particular every pair passing the test is extendible.
\end{lem}
\end{samepage}

\begin{proof} Suppose $A\cup B$ contains a bad set. Its split cannot be $2+2$. If all $4$ occurrences are on one side and the other side is nonempty, choose $p$ on the other side. The $4$ vectors translated by $p$ span $V$, so $3$ of them form a basis. We are reduced, up to exchanging the sides, to $a,b,c\in A$, $p\in B$ with $a+p,b+p,c+p$ a basis.

For $d\in B$ apply the split test to each pair from $a,b,c$ together with $p,d$. With $u=a+p$, $v=b+p$, $w=c+p$ this gives
$$d+p\in\langle u,v\rangle\cap\langle v,w\rangle\cap\langle w,u\rangle=\{0\}$$
so $d=p$. An empty side causes no difficulty. If the union is admissible use a maximal admissible set containing it. The displayed pairs pass the test and none contains another.
\end{proof}

In this example we can give a sharp uniform matrix size.

\begin{samepage}
\begin{thm}\label{optimal} Let $I_d$ be the intersection of the kernels of all ordinary representations $H_{\det}\to M_d(\mathbb C)$. Then
$$I_4=\{0\},\qquad I_1\cap I_2\cap I_3\ne\{0\}$$
so size $4$ is optimal for separation.
\end{thm}
\end{samepage}

\begin{proof} The bilinear form $B(i,j)=\det(i,p,j)$ is the area form on $V/\langle p\rangle$. Write $(u_i,v_i)$ for the $2$ coordinates of $i$ there. In Lemma~\ref{gamma} take
$$\Gamma_i=\mathrm i^{u_i v_i}X^{u_i}Z^{v_i}$$
They have size $2$, and Theorem~\ref{realmodel} doubles this size.

For the converse we realize $M_4(\mathbb C)$ as a quotient. Write $Y=\mathrm iXZ$. On a Fano complement use the $4$ matrices
$$\frac12 X\otimes 1,\qquad \frac12 Y\otimes X,\qquad \frac12 Y\otimes Y,\qquad \frac12 Y\otimes Z$$
and put zero elsewhere. Their squares sum to $1$. Distinct matrices anticommute, giving the negative sign on each distinct triple, and their scalar squares give the positive sign on repetitions. Pairwise products of the last $3$ generate $1\otimes M_2(\mathbb C)$. We therefore obtain both $X\otimes 1$ and $Y\otimes 1$, proving surjectivity. By Amitsur and Levitzki \cite{AL}, the standard polynomial
$$s_6(A_1,\ldots,A_6)=\sum_{\sigma\in S_6}\operatorname{sgn}(\sigma) A_{\sigma(1)}\ldots A_{\sigma(6)}$$
vanishes on $M_1,M_2,M_3$ and is not an identity on $M_4$. Lift a nonvanishing evaluation through the quotient. The resulting element escapes $I_4$ and belongs to each $I_d$ for $d<4$.
\end{proof}

For comparison, in the compact real sphere the $2$ supports must have admissible union. Indeed the squares are central by the cubic on $i,i,j$. In an irreducible representation each surviving coordinate is therefore invertible. Lemma~\ref{splitzero} excludes a bad set. Independence on the remaining pairs follows by taking $b_i=\bar a_i$ on a common admissible set in Theorem~\ref{realmodel}. A bihomogeneous polynomial in $a,\bar a$ vanishing on the unit sphere vanishes everywhere by radial scaling, and the change to real and imaginary parts is invertible over $\mathbb C$.

We can now describe the kernel of the map from the abstract real sphere algebra to its compact image. At each length the words on admissible supports, sorted separately in each parity, are independent in the compact image by the preceding monomial test. For mixed lengths separate the parities by the simultaneous change of sign and pad within each parity by $\sum x_i^2=1$. Thus the kernel is spanned by forbidden words. Pick $4$ occurrences with $q=-1$. A split $2+2$ gives zero by Lemma~\ref{splitzero}. For a split $3+1$ sort by parity to bring the $4$ occurrences and one more letter of the minority parity into $5$ consecutive slots, starting in the majority parity. A split $4+0$ reduces to this case by choosing any occurrence $p$ of the other parity and using
$$q(a,b,c,d)=q(p,b,c,d)q(a,p,c,d)q(a,b,p,d)q(a,b,c,p)$$
which follows by cancellation. One factor is negative. This proves generation by the forbidden quintics.

For a set of size $s>0$ the number of multisets of size $l$ with exactly that support is $\binom{l-1}{s-1}$ for $l\geq s$, and zero otherwise. The empty support occurs only for $l=0$. Multiplying the counts for the $2$ parities and summing over the respective pairs gives the following dimensions at each exact length.
$$
\begin{array}{|c|rrrrrrrrr|}\hline
l&0&1&2&3&4&5&6&7&8\\
\hline H_{\det}&1&7&49&196&616&1470&3094&5817&10248\\
 \text{compact image}&1&7&49&196&616&1358&2870&5152&9142\\ \hline
\end{array}
$$
The first difference is
$$1470-1358=4\left(\binom74-7\right)=112$$
since exactly the $7$ complements are admissible among the $4$-element sets. Each of the other $28$ has $4$ choices for the repeated label in $a p b p c$.

The small word counts and octonionic supports are checked by \texttt{checks.py} through the local driver \texttt{check.py}.

\section{The compact sphere}

Return to complex coordinates. Write $X_{S,\varepsilon}[T]$ for the section obtained by setting $z_i=0$ off $T$. Since a matching uses the same labels on both sides, the resulting presentation is exactly the one on $T$ with the restricted sign. By a union of sections we mean that the restriction maps have zero intersection of kernels.

\begin{samepage}
\begin{thm}\label{union} The compact signed sphere satisfies
$$X_{S,\varepsilon}=\bigcup_{T\ {\rm maximal\ admissible}} X_{S,\varepsilon}[T]$$
For any admissible $T$ choose $p\in T$ and put $b_{ij}=\varepsilon_{ipj}$. On this section every lift of $\sigma$ has sign
$$\eta=\prod_{j<k,\ \sigma(j)>\sigma(k)} b_{i_j i_k}$$
independently of the choice of $p$.
\end{thm}
\end{samepage}

\begin{proof} For a forbidden word $w$, every label of $w$ occurs in both parities in $ww^*$. Lemma~\ref{splitzero} gives $ww^*=0$, so
$$\|\pi(w)\|^2=\|\pi(ww^*)\|=0$$
in every bounded $*$-representation $\pi$.

In an irreducible representation any $2$ nonzero operators $A,B$ in the image can be joined by a word $v$ with $AvB\ne0$. Indeed, a nonzero vector in the range of $B$ is cyclic and the polynomials are dense. Applying this successively to any $4$ nonzero coordinates shows that their labels cannot form a bad set. The representation therefore factors through one of the stated sections. Irreducible representations separate a $C^*$-algebra.

On $T$ we have $\varepsilon_{ijk}=b_{ij}b_{ik}b_{jk}$. This is the cost of the $3$ pairwise crossings of a reversal. In a product of reversals each pair of strands contributes according to the parity of its crossing number. The pairs with odd count are exactly the inversions. The calculation works with every $p\in T$.
\end{proof}

We give the matrix form of the assertion. Write $X_S[T]$ for the ordinary sphere on $T$, with coordinates $u_i$. The following argument also applies before taking the universal completion.

\begin{samepage}
\begin{prop}\label{twisting} For an admissible set $T$ there is an injective homomorphism
$$C(X_{S,\varepsilon}[T])\to C(X_S[T])\otimes M_d(\mathbb C),\qquad z_i\to u_i\otimes\Gamma_i$$
where the $\Gamma_i$ have size $d$ as in Lemma~\ref{gamma}. There is an injection in the reverse direction after amplifying the signed algebra by $M_d(\mathbb C)$. Both statements hold for the abstract $*$-algebras as well.
\end{prop}
\end{samepage}

\begin{proof} The sphere sums are unchanged. The product of the $\Gamma_i$ in a word picks up precisely the sign of Theorem~\ref{union}, also on the starred letters. For the reverse map take $u_i\to z_i\otimes\bar\Gamma_i$, with entrywise conjugation. The composite after amplification sends
$$z_i\to z_i\otimes\bar\Gamma_i\otimes\Gamma_i$$
The last $2$ factors fix $d^{-1/2}\sum_j e_j\otimes e_j$. Compression to this vector recovers the original polynomial. This works by continuity on the completions, and in the opposite order with the $2$ factors interchanged.
\end{proof}

In particular the abstract algebra of a section embeds into its completion precisely when the corresponding ordinary algebra does. For example, if the sign is negative on all distinct triples, take $b_{ij}=-1$ for $i\ne j$ and $b_{ii}=1$. This gives the usual twist of \cite{mon}. Indeed its cost on each reversal is correct, so the same proof of the inversion formula applies.

\begin{samepage}
\begin{thm}\label{fano} For the octonions we have the decomposition
$$X_{S,\det}= \bigcup_{L}X_S[L]\ \cup\ \bigcup_{L}\bar X_S[I-L]$$
where $L$ runs through the $7$ lines of the Fano plane and the bar denotes the usual twist. On the twisted sections the matrix size $d$ in Proposition~\ref{twisting} can be taken to be $2$.
\end{thm}
\end{samepage}

\begin{proof} The maximal admissible sets are the planes of Section 2 with $0$ removed when present. $3$ distinct labels in a line are linearly dependent. In its complement they are independent, since the sum of $2$ elements of the complement belongs to the plane through $0$. Apply Theorem~\ref{union} and the matrices of Theorem~\ref{optimal}.
\end{proof}

There is a reason for using all lifts in Definition~\ref{signed}. For a bad set $\{a,b,c,p\}$ put these labels in order on a $4$-cycle. Let $P_i$ be the individual site projections and $U$ the forward shift, $(U\xi)_s=\xi_{s+1}$. Then $Z_i=P_i U$ satisfies both sphere sums and the signed alternating cubics. Indeed
$$Z_i Z_j^* Z_k=\delta_{ij}\delta_{jk}Z_i,\qquad Z_a Z_b Z_c Z_p=P_a\ne0$$
because the positive word goes once around the cycle. Thus signing the cubics alone would give a different complex sphere already when $G$ is empty.

Here is one pair of sections. We denote the binary vectors by their integer labels from $1$ to $7$, so that $1+2=3$ in the vector space.

\begin{center}
\begin{tikzpicture}[scale=.84]
\foreach \offset in {0,6.6}{
\begin{scope}[xshift=\offset cm]
\coordinate (n1) at (0,3.4641);
\coordinate (n2) at (-2,0);
\coordinate (n4) at (2,0);
\coordinate (n3) at (-1,1.73205);
\coordinate (n5) at (1,1.73205);
\coordinate (n6) at (0,0);
\coordinate (n7) at (0,1.1547);
\draw[black!42] (n1)--(n2)--(n4)--cycle (n1)--(n6) (n2)--(n5) (n4)--(n3) (n7) circle (1.1547);
\ifdim\offset pt=0pt
\draw[plane,very thick] (n1)--(n2);
\foreach \j in {1,2,3} \node[circle,fill=plane,text=white,inner sep=2.2pt,font=\small] at (n\j) {\j};
\foreach \j in {4,5,6,7} \node[circle,draw=black!35,fill=white,text=black!55,inner sep=2pt,font=\small] at (n\j) {\j};
\node[plane] at (0,-.7) {$X_S[\{1,2,3\}]$};
\else
\foreach \j in {4,5,6,7} \node[circle,fill=capset,text=white,inner sep=2.2pt,font=\small] at (n\j) {\j};
\foreach \j in {1,2,3} \node[circle,draw=black!35,fill=white,text=black!55,inner sep=2pt,font=\small] at (n\j) {\j};
\node[capset] at (0,-.7) {$\bar X_S[\{4,5,6,7\}]$};
\fi
\end{scope}}
\end{tikzpicture}
\end{center}

Every $2$ labels belong to a line. On a triple the scalar point with the $3$ entries $1/\sqrt3$ and all others zero exists precisely when the sign is positive. Thus the scalar points recover the labeled sign. Restriction to one line recovers the semigroup from finite matrix points by \cite{split}. These $2$ tests use different parts of the same sphere.

\section{Joint spectra and coordinate ranks}

Theorem~\ref{union} describes the support of an irreducible point. For an arbitrary matrix point $Z=(Z_i)$, a nonzero coordinate can have a kernel. The left and right moduli of the coordinates allow us to describe all these possibilities using only the alternating cubics and the support condition.

Let $T$ be nonempty and admissible. Choose $p\in T$. Put
$$B_{ij}=\frac{1-\varepsilon_{ipj}}2\qquad(i,j\in T),\qquad 2h=\operatorname{rank}_{\mathbb F_2}B$$
This is the rank of a single alternating form on the even-weight subspace of $\mathbb F_2^T$ in the basis $e_i+e_p$ for $i$ different from $p$. Changing the base to $r$ replaces the matrix entries of the form by $B_{ij}+B_{ir}+B_{rj}$, as follows from $q=1$. Hence the rank is intrinsic. For a trilinear sign it is the rank of the contraction with $p$ on the direction space of $T$, by pullback along the surjection onto that space.

Put $c(T)=2^h$. A probability vector $\lambda$ on $I$ has support $T_\lambda=\{i:\lambda_i>0\}$.

\begin{samepage}
\begin{thm}\label{modulispectrum} At a finite dimensional $*$-point $Z=(Z_i)$ the $2$ families
$$D_i=Z_iZ_i^*,\qquad E_i=Z_i^*Z_i$$
are each commuting and have the same joint eigenvalue list, with multiplicities. A finite nonempty list of probability vectors occurs exactly when
$$T_\lambda\text{ is admissible},\qquad c(T_\lambda)\mid\operatorname{mult}(\lambda)$$
for each vector $\lambda$ in the list.
\end{thm}
\end{samepage}

\begin{proof} The cubic with a repeated label gives $D_i Z_j=Z_j E_i$. Applying this and its adjoint to $D_j$ and $E_j$ proves commutativity within each family. Both sums are the identity. For a common candidate $\lambda$ denote the respective joint eigenspaces by $H_D(\lambda),H_E(\lambda)$, allowing a zero space. Each $Z_i$ maps the second to the first and its adjoint maps the first to the second. For $\lambda_i>0$ we obtain the inverse unitaries
$$\frac{Z_i}{\sqrt{\lambda_i}}:H_E(\lambda)\to H_D(\lambda),\qquad \frac{Z_i^*}{\sqrt{\lambda_i}}:H_D(\lambda)\to H_E(\lambda)$$
by restricting the equalities $Z_i^*Z_i=E_i$ and $Z_iZ_i^*=D_i$. Thus the multiplicities agree, even though the $2$ subspaces need not coincide.

On a nonzero pair of these spaces every alternating product $Z_aZ_b^*Z_cZ_d^*$ with all $4$ labels in $T_\lambda$ is invertible on $H_D(\lambda)$. Lemma~\ref{splitzero} forces $T_\lambda$ to be admissible. Choose $p\in T_\lambda$. On $H_D(\lambda)$ we obtain unitaries with the relations
$$Y_i=\frac{Z_iZ_p^*}{\sqrt{\lambda_i\lambda_p}},\qquad Y_iY_j=b_{ij}Y_jY_i\qquad(i,j\in T_\lambda)$$
by the alternating cubic. Their squares commute with the whole family. Restrict to a simultaneous eigenspace of the squares and rescale the $Y_i$ by phases to involutions. Products for a symplectic basis modulo the radical of $B$, adjusted by phases, yield $h$ anticommuting pairs commuting across pairs. They give a unital representation of $M_2(\mathbb C)^{\otimes h}$, proving divisibility.

Conversely on a block of dimension $c(T_\lambda)$ take involutions $\Gamma_i$ of the prescribed commutation type on $T_\lambda$. They exist by using one Pauli pair on each symplectic plane of the form modulo its radical and adjusting phases. Set
$$Z_i=\begin{cases}\sqrt{\lambda_i}\,\Gamma_i & i\in T_\lambda,\\ 0&i\notin T_\lambda\end{cases}$$
so that $D_i=E_i=\lambda_i 1$. These matrices satisfy the real sphere equations and the signed cubics, hence all lifted relations by Proposition~\ref{limits}. Repeating blocks realizes the list.
\end{proof}

For example take $3$ labels forming a negative triple. On these labels the probability vectors
$$\lambda=(1/2,1/3,1/6),\qquad \nu=(1/2,1/2,0)$$
have costs $2,1$. Thus the list $(\lambda,\lambda,\nu)$ occurs in size $3$, whereas $(\lambda,\nu,\nu)$ cannot occur in any order.

\begin{samepage}
\begin{cor}\label{rankcover} At a $*$-point of size $d$ the possible dimension and rank vectors are exactly
$$\big(d,(\operatorname{rank} Z_i)_{i\in I}\big)=\sum_{j=1}^k c(T_j)(1,\mathbf1_{T_j})\qquad(k\ge1)$$
where $T_j$ are nonempty admissible sets, possibly repeated, and $\mathbf1_T$ denotes the indicator of $T$. For any nonempty prescribed support $U\subset I$ the least dimension is
$$d_{\min}(U)=\min\left\{\sum_j c(T_j):\quad U=\bigsqcup_j T_j,\quad T_j\text{ nonempty and admissible}\right\}$$
Every larger dimension occurs. Requiring all active coordinates invertible instead forces $U$ to be admissible and gives precisely the positive multiples of $c(U)$.
\end{cor}
\end{samepage}

\begin{proof} The spectrum of $E_i$ in Theorem~\ref{modulispectrum} yields
$$\operatorname{rank}Z_i=\operatorname{rank} E_i=\sum_{\lambda:\,i\in T_\lambda}\operatorname{mult}(\lambda)$$
with each summand divisible by $c(T_\lambda)$. Conversely use the uniform probability vector on each set. For the minimum it suffices to consider partitions, since overlaps can be removed from a cover without increasing its cost. Indeed restriction to a nonempty subset restricts the alternating form on the even-weight space, so the rank cannot increase. Adding scalar points on a fixed label of $U$ fills all larger dimensions. If all active coordinates are invertible then every joint eigenvalue has support exactly $U$.
\end{proof}

For the $7$ octonionic labels the least dimension for full support is $3$. Each Fano line gives a quaternionic subalgebra, as in Baez \cite{Baez}. For instance
$$I=\{1,2,3\}\sqcup\{4,5\}\sqcup\{6,7\},\qquad d_{\min}(I)\le1+1+1=3$$
by taking a Fano line and $2$ pairs. A set of cost one lies on a line, so $2$ such sets cover at most $5$ labels, and a single admissible set has size at most $4$. In general the least dimension for support $U$ is at most $\lceil \#U/2\rceil$ by using pairs and singletons. Equality holds for the sign negative on every distinct triple. Indeed on $t$ labels its matrix on the $t-1$ nonbase indices has all off-diagonal entries one and rank $2[(t-1)/2]$, giving cost at least $\lceil t/2\rceil$.

The cover and partition costs are compared on small examples by \texttt{ranks.py}.

\section{Finite matrices and the first blowup}

Let $m=\min(S-\{0\})$ and $S'=(S-\{0\})-m$. The Arf condition makes $S'$ a numerical semigroup. Its first positive element is $1$ exactly when $m+1\in S$. In terms of the branch this means that the first transform is smooth, allowing the original branch to be smooth too.

The unitary model in \cite{curve} uses only $2$ coordinates. Since $\varepsilon$ is positive on repetitions, any $2$-coordinate section of the signed sphere is ordinary. In particular we retain the following quotient.

\begin{samepage}
\begin{prop}\label{return} For $N\geq2$ let $Q(S)$ be the universal $C^*$-algebra generated by a unitary $U$ and a projection $P$ with $PU^dP=0$ for $d\in G$. There is a surjection from $C(X_{S,\varepsilon})$ to $Q(S)$ given by
$$z_1\to PU,\qquad z_2\to(1-P)U$$
with all other coordinates sent to zero.
\end{prop}
\end{samepage}

\begin{proof} The $2$ sphere sums are $1$. Move the shifts to the right in a word. At height $h$ the coefficient is $U^h P U^{-h}$ or its complement, in both directions. The projections at a gap distance are orthogonal, so all allowed crossings preserve the product. The sum of the $2$ images gives $U$, and the first image times its adjoint gives $P$.
\end{proof}

For example, for $S=\{0,4,6,8,9,\ldots\}$ the cyclic models with a rank one projection in this quotient have sizes $4,6,8,9,\ldots$ by \cite{curve}. The differences starting at $0$ are $4,2,2,1,\ldots$. This calculation concerns the specified cyclic models. Arbitrary points of the sphere include direct sums of characters in every size.

We now consider the entire algebra. Recall that a $C^*$-algebra is residually finite dimensional if its finite dimensional $*$-representations separate its elements.

\begin{samepage}
\begin{thm}\label{rfd} For any sign and $N\ge2$, let $I_{\rm fin}$ be the intersection of the kernels of all finite dimensional $*$-representations of $C(X_{S,\varepsilon})$. Then
$$I_{\rm fin}=\{0\}\quad\Longleftrightarrow\quad m+1\in S,\qquad I_{\rm fin}\cap\mathcal P(X_{S,\varepsilon})=\{0\}$$
where the second assertion holds for every $S$ and $\mathcal P(X_{S,\varepsilon})$ denotes the concrete coordinate polynomial algebra.
\end{thm}
\end{samepage}

\begin{proof} We use the ordinary sphere results of \cite{curve}. If $m+1\in S$, each ordinary section is residually finite dimensional. The assertion is immediate for a singleton. Finite matrix amplification preserves this property, and it passes to subalgebras and finite products. Apply Theorem~\ref{union} and Proposition~\ref{twisting}. For a nonzero concrete polynomial choose a section where it survives, and then a nonzero matrix entry under the injection. This entry is an ordinary coordinate polynomial. The polynomial separation theorem of \cite{curve} applies for every $S$ and finishes this part.

For the converse we need a subalgebra. Fix $2$ labels $1,2$ and set
$$f=z_1z_1^*,\qquad \Phi(b)=\sum_i z_i b z_i^*,\qquad \Psi(b)=\sum_i z_i^* b z_i$$
Put $f_h=\Phi^h(f)$ for $0\leq h<m$, and $f_h=\Psi^{-h}(f)$ for $-m\leq h<0$. On any admissible section containing $1$, the embedding of Proposition~\ref{twisting} sends $f_h$ to the ordinary $f_h$ tensored with the identity. This follows by induction, since $\Gamma_i^2=1$. On the other sections all these images are zero.

In the ordinary case the unitaries $u_h=\exp(2\pi\mathrm i f_h)$ generate the full group $C^*$-algebra with just the commutations
$$u_h u_k=u_k u_h\qquad (|h-k|\in G)$$
by the height calculation of \cite{curve}. On a singleton the commutations still hold. Thus they hold on every section, hence globally. Conversely restriction to the ordinary section $\{1,2\}$ realizes the full universal algebra on these unitaries. The map from the universal algebra to our subalgebra is therefore injective.

If $m+1\notin S$, then $m\geq2$. The pairs $(-m,0)$ and $(1-m,1)$ have internal distance $m$, while their cross distances $1,m-1,m+1$ are gaps. Sending all the remaining unitaries to $1$ shows that
$$C^*(u_{-m},u_0,u_{1-m},u_1)\simeq C^*(F_2\times F_2)$$
with one free factor from each pair. Choi \cite{choi} proved that the full $C^*$-algebra of $F_2$ is residually finite dimensional. For the direct product this property fails, as recalled in \cite{curve}. Its finite dimensional representations factor through the minimal tensor product of the $2$ full free group algebras, whereas the maximal to minimal map has nonzero kernel by the negative solution of the Connes embedding problem by Ji, Natarajan, Vidick, Wright and Yuen \cite{mip} and the equivalence of Kirchberg \cite{kir} explained by Ozawa \cite{ozawa}. This proves the converse.
\end{proof}

For $S=\{0,4,5,6,\ldots\}$ the test is positive, while for the preceding example $S=\{0,4,6,8,9,\ldots\}$ it is negative. The same octonionic sign can be used throughout. We next keep $S$ arbitrary and examine a phenomenon governed by the sign alone.

\section{Relations in every odd degree}

Write $F_n$ for the image of the span of the words of length at most $n$ in $\mathcal A_{S,\varepsilon}$. We use the notation
$$J=\operatorname{span}\{w\mid w\text{ is forbidden}\},\qquad K=\ker(\mathcal A_{S,\varepsilon}\to C(X_{S,\varepsilon})),\qquad K_n=\langle K\cap F_n\rangle$$
Here the brackets mean the algebraic two-sided ideal. By Theorem~\ref{union}, $J\subseteq K$. Both are $*$-ideals. In particular $K_n$ allows the use of all lower degree relations, even ones that might be difficult to identify.

We first describe the part of $K$ made up of polynomials in the $z_i$ alone. The circle acts by $z_i\to t z_i$ for $|t|=1$. We call the final displacement of a word its charge.

\begin{samepage}
\begin{lem}\label{positive} Let $V_n^+$ be the span of the words of length $n$ and charge $n$. Then
$$K\cap V_n^+=\operatorname{span}\{z_{i_1}\ldots z_{i_n}:\{i_1,\ldots,i_n\}\text{ is forbidden}\}$$
and the words with admissible support are linearly independent in the compact algebra.
\end{lem}
\end{samepage}

\begin{proof} Given $i_1,\ldots,i_n$ of admissible support $T$, use a cyclic shift $U$ on $n$ sites with $(U\xi)_s=\xi_{s+1}$. On site $s$, starting at $0$, put the scalar unit vector with label $i_{s+1}$. If $D_i$ are the resulting diagonal coordinate matrices, $D_iU$ is an ordinary Arf point. Indeed a step contributes the entry of $D_i$ at the traversed edge and all coefficients commute. Twist by $\Gamma_i$ on $T$ and extend by zeros. For the resulting matrices $Z_j$ the block in row and column $0$ is
$$(Z_{j_1}\ldots Z_{j_n})_{00}=\left(\prod_{s=1}^n\delta_{i_s j_s}\right)\Gamma_{i_1}\ldots\Gamma_{i_n}$$
so just the prescribed word survives among positive words of length $n$, with an invertible matrix coefficient. The last assertion now follows from Theorem~\ref{union}.
\end{proof}

Consider a bad $4$-element set $\{a,b,c,p\}$. Choose $r\geq2$ and a nonempty subset $T\subset\{1,\ldots,r-1\}$. We use the word
$$
W_T=z_a z_p\left(\prod_{j=1}^{r-1}z_{i_j}z_p\right)z_c,
 \qquad i_j=\begin{cases}b&j\in T,\\p&j\notin T\end{cases}
$$
We take the product in increasing order of $j$. The letters at even positions are all $z_p$. For $r=2$ this gives $z_a z_p z_b z_p z_c$. Every $W_T$ belongs to $J$.

\begin{samepage}
\begin{thm}\label{infinite} For every $S$ and $r\ge2$ the family
$$\{W_T+K_{2r},\ W_T^*+K_{2r}:\ \emptyset\ne T\subseteq\{1,\ldots,r-1\},\ q(a,b,c,p)=-1\}$$
is linearly independent in $\mathcal A_{S,\varepsilon}/K_{2r}$, with all ordered choices of $a,b,c,p$ included. Thus if a bad set exists, $K$ is not finitely generated.
\end{thm}
\end{samepage}

\begin{proof} We construct ordinary matrix points of the abstract complex algebra. Use letters $x_i,y_i$ for the images of $z_i,z_i^*$, respectively. They can be chosen independently subject to the relations in the presentation. We need these points to kill the full ideal $K_{2r}$.

Fix $a,b,c,p$. On a cycle of length $4r$, use the shift $U$ of Lemma~\ref{positive}. For any $R\subset\{1,\ldots,r-1\}$ let $P_a,P_b,P_c$ be the diagonal projections on
$$\{0\},\qquad \{2j\mid j\in R\},\qquad \{2r\}$$
respectively. With the matrices of Lemma~\ref{gamma} put
$$
\begin{aligned}
 x_p&=U\otimes1,& y_p&=U^{-1}\otimes1,\\
x_i&=P_i U\otimes\Gamma_i,& y_i&=0\qquad(i=a,b,c)\end{aligned}
$$
All other entries are zero. Denote evaluation by $\rho_R$.

\begin{center}
\begin{tikzpicture}[x=.82cm,y=1cm]
\draw[black!55,->] (-.45,0)--(10.85,0);
\foreach \x in {0,...,10}{
\fill[black!55] (\x,0) circle (1.45pt);
\node[below,font=\small] at (\x,-.06) {$\x$};}
\foreach \x/\lab in {0/a,2/b,6/b,10/c}{
\fill[capset] (\x,0) circle (3pt);
\node[above,capset] at (\x,.05) {$\lab$};}
\draw[plane,->] (10,-.6) to[bend left=12] node[below,font=\small] {$10$ more steps} (0,-.6);
\end{tikzpicture}

{\small The first half of the cycle for $r=5$ and $R=\{1,3\}$.}
\end{center}

The sphere sums are clear. In any fixed row the scalar part of a path product agrees with that of a matched word. Indeed each marked step must be positive and its height specifies its site relative to that row. In a nonzero row all letters other than $p$ occur on one position parity, since all the marked sites are even. This property persists throughout any lift. An exchange of these letters costs $\varepsilon_{ipj}$, which is exactly the cost of exchanging the corresponding matrices. Exchanges in the other parity interchange $2$ copies of $p$ and cost $1$. Thus $\rho_R$ satisfies every relation, including the identity lifts.

We next show that omitting $a$ or $c$, or both, gives an evaluation which kills all of $K$. In any of these cases the remaining labels are admissible. Let $P$ be the sum of the retained marked projections. For $0<t<1$ and $|\lambda|=1$ take
$$Z_p=(1-P+\sqrt{1-t^2}P)U\otimes1,\qquad Z_i=t\lambda P_i U\otimes\Gamma_i$$
on the retained marks, with the actual adjoints. Before twisting, these are scalar unit vectors on the sites followed by a shift. Thus we have bounded points by Proposition~\ref{twisting}. For $f\in K$, the matrix $f(Z,Z^*)$ is a Laurent polynomial in $\lambda$ vanishing on the circle. It therefore vanishes at $\lambda=1/t$ as well, where the factors in the adjoint letters are evaluated using $\lambda^{-1}$. The weights on a mark become
$$t\lambda=1,\qquad t\lambda^{-1}=t^2$$
in the forward and backward directions respectively. Letting $t$ tend to zero gives the stated ordinary evaluation.

No path of length at most $2r$ can use both marked steps at $0$ and $2r$. Their starting sites are at distance $2r$ and the path has at most $2r-1$ moves between step starts. Consequently on $F_{2r}$ we have
$$\rho_R=\rho_R^{\,\widehat a}+\rho_R^{\,\widehat c} -\rho_R^{\,\widehat a\,\widehat c}$$
where a hat indicates omission. This identity is just inclusion-exclusion on each word and each row. It proves that $\rho_R$ kills $K\cap F_{2r}$ and therefore $K_{2r}$.

Finally the block in row $0$ and column $2r+1$ is
$$\rho_R(W_T)_{0,2r+1}=\mathbf 1_{\{T\subseteq R\}}\,\Gamma_a\Gamma_b^{\#T}\Gamma_c$$
with an invertible product whenever $T\subseteq R$. A different ordered choice cannot contribute. All $4$ labels must occur, the even positions force $p$, and the first and last sites force $a,c$. The adjoint words vanish. Induction on $\#R$ in the resulting subset sums proves independence of the positive words. Applying the involution gives the assertion for their adjoints. Any finite generating set for $K$ would be contained in some $F_n$, which is impossible.
\end{proof}

The proof used only the $4$ labels under consideration. For the octonions we can also prove that the list exhausts the new relations of highest charge.

\begin{samepage}
\begin{cor}\label{countnew} For the octonions and $r\ge2$ we have
$$\dim\frac{(K\cap V_{2r+1}^+)+K_{2r}}{K_{2r}}=672(2^{r-1}-1)$$
for the new relations on positive words of length $2r+1$. The same result holds in negative charge, and even lengths contribute no new relations of highest absolute charge.
\end{cor}
\end{samepage}

\begin{proof} More precisely we take $K$ intersected with the span of the indicated words and map this intersection to the quotient. By Lemma~\ref{positive} it suffices to inspect forbidden words. A word containing a proper forbidden consecutive subword is already accounted for. By Lemmas~\ref{splitzero} and \ref{fans} one parity must consist entirely of a single label $p$. If the word starts or ends on that parity we can remove this endpoint and still have a forbidden word, since another $p$ remains. Thus the length is odd and all even positions are $p$.

Translate the odd labels by $p$. They must span $\mathbb F_2^3$. Deleting either endpoint leaves dimension at most $2$. Hence the interior odd labels after translation span a space of dimension exactly $1$. They are $0$ and $b+p$, with $b+p$ occurring at least once. The endpoints $a+p,c+p$ complete a basis. This is precisely the list of Theorem~\ref{infinite}. The count is
$$28\cdot4\cdot6\cdot(2^{r-1}-1)=672(2^{r-1}-1)$$
from the bad set, the choice of $p$, the order of the other letters and the nonempty subset of $\{1,\ldots,r-1\}$.
\end{proof}

How many new relations occur in each intermediate charge? The end labels still matter, but the path between them can now turn back.

The finite positive-word computations use \texttt{odd.py}.

\section{Walks with marked steps}

We take the octonionic sign. We give a basis of $J$ as a vector space, allowing the length to vary. The sphere sums identify words of different lengths, so it is important to say which part of a walk can be erased.

By Lemma~\ref{fans} we need only consider a forbidden word with one parity entirely labeled $p$. This label and the parity are unique, since otherwise the support would have size at most $2$. Mark each label $i\ne p$. The vectors $i+p$ at the marks span $\mathbb F_2^3$.

\begin{samepage}
\begin{lem}\label{erase} At any cut $w=uv$ of such a word we have
$$u z_p z_p^* v=uv=u z_p^* z_p v$$
provided the word $uv$ after erasure still has the specified marks and contains $p$.
\end{lem}
\end{samepage}

\begin{proof} Expand $1$ at the desired place by the corresponding sphere sum. Insertion leaves the old parities unchanged. A summand with label $d\ne p$ would now have both $p$ and $d$ on the constant parity. It is zero by Lemmas~\ref{splitzero} and \ref{fans}, since the other parity contains at least $3$ distinct labels. Only the summand with $p$ remains.
\end{proof}

Consequently between $2$ marks, or before the first or after the last, we can use any path of $p$ steps with the specified endpoints. Indeed a walk on a line reduces to its straight path by erasing backtracks. Between consecutive marks the number of unmarked steps is odd, so at least one $p$ remains there.

For each mark record its label, direction and lower edge height, in order. We call the resulting list a marked list. $2$ lists are equivalent if one can get from one to the other by interchanging neighbors whose heights are equal or differ by a gap. The following fact explains the choice of equivalence.

\begin{samepage}
\begin{lem}\label{move} Let $i,j$ be consecutive marks of a word $w$, at heights $h,k$. If $|h-k|\in\{0\}\cup G$, there is a word $w'$ with
$$w=\varepsilon_{ipj}w'$$
obtained by interchanging these marks with their directions and heights attached. The unmarked paths may change in this operation.
\end{lem}
\end{samepage}

\begin{proof} All marked sources have the same parity. At equal heights this forces equal directions. Reduce the intervening path to one step and apply the alternating cubic.

For a gap $d>0$ use the crossing lemma of \cite{split}. It gives $2$ matched closed walks in which the visits to the edges of heights $0,d$ occur in opposite orders, up to a common translation. Each extreme edge is used once in each direction. Recall the idea of the construction. Join the integers in $[0,d]$ at distances in $S-\{0\}$. The endpoints lie in different components by the Arf condition. For the component $H$ of $0$ we therefore have
$$0\in H,\qquad d\notin H,\qquad |a-b|\in G\quad(a\in H,\ b\in[0,d]-H)$$
with $a,b$ integral. Color $H$ in one color and the rest in another. The walks in the crossing lemma visit the oriented edges of each color in the same order. Only different colors cross, and these crossings are allowed.

Translate the $2$ extreme edges to the prescribed heights and mark the required direction on each. Give every other step label $p$. To fit the first walk between the preceding and following marks, join its base point to the required endpoints by $p$ paths. At the ends of the word use the initial and final vertices instead. This replacement for the original $2$ marks and their connecting paths is permitted by Lemma~\ref{erase}, since the $2$ marked steps occur in the original order at the original vertices. Apply the matching and reduce the $p$ paths again. Throughout the lift the $2$ marks occupy one parity, and every other label in the matched part is $p$. The only cost is their interchange. In particular the exchange works for either orientation at each extreme, provided the $2$ sources have the same parity.
\end{proof}

For the converse we need a way of reading off the marked list from a polynomial. We use a different letter for each oriented and labeled edge. A product of these letters records the order of the marked visits.

\begin{samepage}
\begin{thm}\label{basis} For a forbidden walk $w$ with constant label $p$ on one parity, write $\delta(w)$ for the parity of the marks and $M(w)$ for their ordered list of labels, directions and heights. A basis of $J$ consists of one word for every realizable value of
$$\big(p,\delta(w),s_n,[M(w)]\big),\qquad \operatorname{span}_{\mathbb F_2}\{i+p:i\text{ marked}\}=\mathbb F_2^3$$
where $n$ is the length of $w$, $s_n$ its final vertex and brackets denote the class under allowed neighboring exchanges. $2$ words with the same data agree up to the product of the signs of the marked interchanges.
\end{thm}
\end{samepage}

\begin{proof} The preceding lemmas give spanning. Indeed we can first bring the marks into the desired order. Their heights and directions then determine both ends of each intervening path. The endpoint of the last path is part of the data.

For independence, fix $p$ and introduce symbols $c(i,e,h)$ for $i\ne p$, $e=\pm1$ and $h\in\mathbb Z$. Let $D$ have as basis all lists of symbols modulo the indicated neighboring exchanges, with multiplication by concatenation. This is well defined since each exchange can be made in any longer list. In particular inequivalent lists are linearly independent by construction.

Use matrices with rows and columns indexed by $\mathbb Z$ and with entries in $D\otimes M_2(\mathbb C)$. We use only matrices with finitely many diagonals. In row $n$ the only possible nonzero entry of $z_i^e$ is in column $n+e$ and is given by
$$
\begin{cases}
 1 & i=p,\\
 c(i,e,\min(n,n+e))\otimes\Gamma_i & i\ne p,\ n\text{ even},\\
0 & i\ne p,\ n\text{ odd}\end{cases}
$$
As in Section 6 these are ordinary algebra representations, with both orientations specified separately. Each sphere sum has only the $p$ term. A matched pair of words has the same zero rows, since directions and heights determine the sources. On a surviving row the lists of symbols agree in $D$. Indeed a permutation of the marks can be achieved by exchanging neighboring inverted pairs, and these pairs have allowed distances. The matrix products acquire the prescribed sign, as all marks are on one parity and $\Gamma_i\Gamma_j=\varepsilon_{ipj}\Gamma_j\Gamma_i$.

On forbidden words this representation kills all other choices of the constant label. Read row $0$ for marks at odd positions and row $1$ for marks at even positions. Each row kills the opposite case. The column gives the endpoint relative to the row. The list in $D$ is translated by the initial row, and its coefficient is a product of invertible matrices. Distinct basis candidates are therefore independent. In particular no choice of the sequence of interchanges can change the resulting sign.
\end{proof}

For instance we can use this description to recover the semigroup without using a single ordinary Fano section. Fix $a,b,c,p$ with $q(a,b,c,p)=-1$. Given $d>0$, put a mark $a$ on edge $0$ pointing up and a mark $b$ on edge $d$, pointing up for even $d$ and down for odd $d$. Both sources are even. Put a third mark $c$ on edge $0$ pointing up. Connect them with $p$ steps, starting and ending at $0$. Call the $2$ resulting words $w_{abc}$ and $w_{bac}$, in the indicated orders.

\begin{samepage}
\begin{cor}\label{recover} For these words the equivalence
$$w_{abc}=\varepsilon_{apb}w_{bac} \quad\Longleftrightarrow\quad d\in G$$
holds in the abstract algebra. Both words vanish in the compact algebra for every $d$.
\end{cor}
\end{samepage}

\begin{proof} At a gap use Lemma~\ref{move}. At a forbidden distance the relative order of $a,b$ cannot change, even if $c$ moves. Use Theorem~\ref{basis} for independence and Theorem~\ref{union} for the last assertion.
\end{proof}

This argument also gives finite ordinary matrix points on the part of the algebra missed by all bounded $*$-representations.

\begin{samepage}
\begin{prop}\label{finite} For the octonionic sign we have
$$J\cap\bigcap_\rho\ker\rho=\{0\}$$
where $\rho:\mathcal A_{S,\det}\to M_d(\mathbb C)$ ranges over ordinary matrix representations of all finite sizes.
\end{prop}
\end{samepage}

\begin{proof} For a finite linear combination in the proof of Theorem~\ref{basis}, let $l$ bound the lengths of its representative words. Choose
$$g=\max(G\cup\{0\}),\qquad M>2l+g+4,\qquad M\in 2\mathbb N$$
and replace the line by a cycle of length $M$. Index the symbols by heights modulo $M$, allowing exchanges for differences congruent to $0$ or to a signed gap. The height of an oriented edge is the source for an up step and the source minus one for a down step, even at the seam of the cycle.

The same formula gives a representation since every allowed exchange on the line stays allowed. In the chosen row no $2$ distinct endpoints are identified. On the interval of heights visited, no new exchanges occur by the choice of $M$. Finally kill lists of length greater than $l$ in the coefficient algebra. They span an ideal and the quotient is finite dimensional, since there are now finitely many symbols. Its left regular representation keeps the nonzero entry of our calculation.
\end{proof}

\section{Counting relations by charge}

We can now compare $3$ computations. On the real sphere the first loss on passing to bounded points has dimension $112$. On the complex sphere there are the $2$ alternating lifts of each of these words. They give $224$ independent elements, by the real quotient and the $2$ charges $1,-1$. We count here all the forbidden words of length $5$, without imposing alternation.

\begin{samepage}
\begin{thm}\label{quintic} Let $J(5)$ denote the span in $\mathcal A_{S,\det}$ of the forbidden words of length exactly $5$. We have
$$
\dim J(5)=
 \begin{cases}
 16352 & S=\mathbb N_0,\\
13664 & S\ne\mathbb N_0\end{cases}
$$
In each case $J(5)$ is a subspace of the kernel of passage to the compact sphere.
\end{thm}
\end{samepage}

\begin{proof} A surviving word has the labels $a,p,b,p,c$ with $q(a,b,c,p)=-1$. Fix the set and $p$. There are $6$ orders of the other labels and $32$ direction strings. We must identify the marked lists of Theorem~\ref{basis}. Marked steps start at even vertices, so an even height indicates an up step, an odd height a down step.

Reflecting the walk changes the sign of the endpoint and sends $h$ to $-1-h$. Thus the counts for opposite endpoints agree. It suffices to treat the $3$ positive endpoints $1,3,5$.

For endpoint $1$ the $10$ ordered height lists at odd positions are
$$
\begin{array}{|rrrrr|}\hline
(-1,-2,0)&(-1,-1,0)&(-1,0,0)&(-1,0,1)&(0,-1,0)\\
(0,0,0)&(0,0,1)&(0,1,0)&(0,1,1)&(0,2,1)\\ \hline
\end{array}
$$
They are obtained by placing the $2$ down steps among $5$ slots. For endpoint $3$ the lists are $(-1,0,2),(0,0,2),(0,1,2)$, $(0,2,2),(0,2,3)$, and for endpoint $5$ there is only $(0,2,4)$.

For endpoint $1$ there are $2$ multisets which occur twice. With heights $-1,0,0$ the exceptional height can occur first or second. If $1$ is a gap, the $3$ assignments of the exceptional label determine the class. Otherwise its order relative to both other labels is fixed. For each exceptional label there is one possibility with this height first and $2$ with it in the middle. Thus we get $9$ classes. The same count holds for $0,0,1$. In all the other lists repeated heights are consecutive and no other order of the heights has the same multiset. We just assign distinct labels to the heights, up to permutations at repeated heights.

The result for each choice of the bad set and $p$ is as follows, including the reflection.
$$
\begin{array}{|c|rrr|r|}\hline
& |s_5|=1&|s_5|=3&|s_5|=5&\text{total}\\
 \hline 1\notin G&86&48&12&146\\
 1\in G&62&48&12&122\\ \hline
\end{array}
$$
Multiplying by the $28\cdot4=112$ choices of the bad set and $p$ gives
$$112\cdot146=16352,\qquad 112\cdot122=13664$$
for $1\in S$ and $1\in G$, respectively. The first case forces $S=\mathbb N_0$.
\end{proof}

The difference $2688$ thus comes entirely from the $2$ charges of absolute value $1$. For example, consider the exchange of marked heights
$$(0,1,0)\to(1,0,0)$$
which is allowed for the cusp and forbidden for the smooth branch. The question at a general distance $d$ is answered by Corollary~\ref{recover} using longer walks.

The comparison of the possible matchings uses \texttt{marked.py}. We now count modulo the ideal generated in lower degrees. There are $2$ issues. A short polynomial could be a combination of long forbidden words. Also a word with no short forbidden factor might acquire one by exchanging marks.

Put $J_n=\langle J\cap F_n\rangle$. Write each mark as a directed edge $x_j\to y_j$ with its label attached. For a consecutive block $B$ of $t$ marks, numbered afresh, put
$$c(B)=t+\sum_{j=1}^{t-1}|y_j-x_{j+1}|$$
This is the length obtained by joining the marks with straight paths of $p$ steps. Call $B$ spanning if the labels translated by $p$ span $\mathbb F_2^3$. For a marked list $M$ of Theorem~\ref{basis} put
$$\mu(M)=\min\{c(B):B\text{ is a spanning block in some }M'\in[M]\}$$
In this minimum the initial and final paths outside the block cost nothing.

\begin{samepage}
\begin{thm}\label{blocklength} For the octonions we have
$$J\cap F_n=\operatorname{span}\{w:w\text{ forbidden},\ |w|\le n\}$$
In the basis of Theorem~\ref{basis}, $J_n$ is spanned by exactly the vectors with $\mu(M)\le n$. In particular $J_{2r}=J_{2r-1}$ for every $r\ge1$.
\end{thm}
\end{samepage}

\begin{proof} Use the representations in the proof of Theorem~\ref{basis} for every $p$, reading rows $0,1$. Keep only coefficients of lists whose translated labels span $\mathbb F_2^3$. These linear maps still separate $J$. They kill every word of admissible support. Indeed a surviving list of rank $3$ has at least $3$ marks, with $p$ between them. The label $p$ and any $3$ marks independent after translation form a bad set by the determinant formula in Section 2. Thus the span of the admissible words meets $J$ only at zero. Splitting any representative of length at most $n$ into its admissible and forbidden terms proves the first formula.

Now multiply a short forbidden word on the left and right by arbitrary words. If the result is nonzero, its constant label must be the same $p$, since the original marks include $3$ distinct labels on one parity. Its list contains the old marks consecutively, up to translation of heights. Their straight paths are no longer than the old paths. Thus every such product has $\mu(M)\le n$.

Conversely, exchange marks to realize the minimum and straighten the paths inside the minimizing block, by Lemmas~\ref{move} and~\ref{erase}. All sources have the same parity, so each connector has odd length and contains $p$. The block therefore gives a forbidden factor of length $\mu(M)$. The word belongs to $J_{\mu(M)}$, and $c(B)$ is always odd since it sums $t$ steps and $t-1$ odd lengths.
\end{proof}

For a fixed charge $s$, the new relations from $J$ at degree $n$ are the image of $J\cap F_n$ in $\mathcal A_{S,\det}/J_{n-1}$ at that charge. Thus a basis is given by the distinct data
$$\big(p,\delta(w),s,[M(w)]\big),\qquad |w|=n,\quad s_n=s,\quad \mu(M(w))=n$$
among the nonzero forbidden words. This is a finite count even though the ideal $J_{n-1}$ involves products of arbitrary length.

For $n=2r+1$ it suffices to take the labels of the words $W_T$ in Section 6 and allow all $2^n$ choices of directions. Indeed both endpoints must be marks, since otherwise we can drop one. Removing either endpoint leaves translated rank at most $2$. The interior marks therefore have rank $1$, as in Corollary~\ref{countnew}.

\medskip\noindent\emph{Degree $7$.} Fix a bad set and $p$. Run over the $6$ orders of $a,b,c$ and take
$$a\,p\,i\,p\,j\,p\,c,\qquad (i,j)=(b,p),(p,b),(b,b)$$
For each choice of directions form all lists reachable by allowed swaps. There are at most $24$. Discard the walk if any such list has $3$ consecutive pairwise distinct labels with both connecting distances $1$. This is precisely $\mu=5$. Otherwise count the class once at its endpoint.

Here are the counts for one choice of the bad set and $p$, combining opposite charges. The last column includes all $112$ choices.
$$
\begin{array}{|c|rrrr|r|}\hline
G\cap\{1,2,3\} & |s|=1 & |s|=3 & |s|=5 & |s|=7 & \text{total}\\ \hline
\emptyset &324&264&144&36&86016\\
\{1\}&132&108&120&36&44352\\
\{1,2\}&48&108&108&36&33600\\
\{1,3\}&84&108&120&36&38976\\
\{1,2,3\}&0&84&108&36&25536\\ \hline
\end{array}
$$
Indeed the heights differ by at most $6$. The program \texttt{charges.py} runs the count above for all $14$ restrictions of $S$ to $[0,6]$, obtained by checking the Arf rule whenever its result is at most $6$. Each such restriction extends by adjoining all integers above $6$. The counts agree within each row, and even the totals distinguish the $5$ rows.

For example, consider the following $2$ words of charge $1$.
$$w_2=z_a z_p z_b(z_p^*)^3z_c,\qquad w_3=z_a z_p^3z_b^*z_p^*z_c^*$$
The marked heights are $(0,2,0)$ and $(0,3,1)$ respectively. We claim
$$w_d\in J_5\quad\Longleftrightarrow\quad d\in G\qquad(d=2,3)$$
When $d$ is a gap we can put the marks in order $a,c,b$ for $w_2$ and $b,c,a$ for $w_3$, using also $1\in G$ in the second case. Both lengths become $5$ between the outer marks. If $d\in S$, then $a$ must precede $b$. For $w_2$ also $b$ precedes $c$. For $w_3$ each of the orders $abc,acb,cab$ has length at least $7$.

This test has a simple extension to any distance. Use the marks of Corollary~\ref{recover} and stop just after the last mark. We can now test a gap by the degree at which a single word appears in the ideal filtration.

\begin{samepage}
\begin{cor}\label{gaptest} Let $d\ge2$ and let $v_d$ have marks $a,b,c$ at heights $0,d,0$. Take the first and last steps upwards and the middle mark upwards for even $d$, downwards for odd $d$. Join them by straight $p$ paths. Then
$$|v_d|=2d+3,\qquad s_{2d+3}=1,\qquad v_d\in J_{2d+1}\quad\Longleftrightarrow\quad d\in G$$
for any bad set $\{a,b,c,p\}$.
\end{cor}
\end{samepage}

\begin{proof} The $2$ paths have lengths $d-1,d+1$ for even $d$ and $d,d$ for odd $d$. All $3$ marks are needed to span. For $d\in S$ the middle mark cannot cross either of its neighbors, so $\mu=2d+3$. For $d\in G$ put them in order $a,c,b$. The first connector has length $1$ and the second has length $d-1$ or $d$, giving $\mu\le d+4\le 2d+1$ for $d\ge3$. At $d=2$ the length is $5$.
\end{proof}

\section{Restriction to the sections}

The ordinary faithfulness question raised in \cite{curve} was settled in \cite[Theorem 11.2]{vanishing}. In the notation of that paper the forbidden distances are $D=S-\{0\}$. For $N\ge2$ the ordinary abstract algebra embeds into its compact realization. For $N=1$ the same assertion follows from the inclusion of $\mathbb C[z,z^{-1}]$ in $C(\mathbb T)$.

For a nonempty admissible $T$ let $\rho_T$ denote restriction to the abstract algebra on $T$, and put
$$R=\bigcap_{T\ {\rm maximal\ admissible}}\ker\rho_T, \qquad d=\max\{\#T\mid T\ {\rm admissible}\}$$
Thus $J\subseteq R\subseteq K$ by Theorem~\ref{union}. These inclusions involve $3$ operations, deleting forbidden words, testing algebraic sections, and testing bounded representations.

\begin{samepage}
\begin{prop}\label{boundR} For every sign and numerical Arf semigroup we have
$$K=R,\qquad K^d\subseteq J$$
For the octonions one can take $d=4$.
\end{prop}
\end{samepage}

\begin{proof} Restriction to any nonempty admissible $T$ factors through restriction to a maximal one. Its kernel is
$$\ker\rho_T=\langle z_i,z_i^*:i\notin T\rangle$$
since setting those letters to zero gives exactly the presentation on $T$.

Given $f_1,\ldots,f_d\in R$, expand $1=\sum_i z_i z_i^*$ at the left of their product. A term now starts with a word supported on a singleton. If the current prefix has admissible support $T$, express the next $f_j$ as a sum of words each containing a label outside $T$. This is possible by the kernel description, and the expression can depend on the prefix. Each new prefix therefore increases its support by at least one. Once a prefix is forbidden the remaining product belongs to $J$. After $d$ factors no admissible prefix can remain.

Ordinary faithfulness passes to each signed section by Proposition~\ref{twisting}. Any element of $K$ restricts to zero on every such abstract section, proving $K=R$. Finally use Theorem~\ref{fano}.
\end{proof}

Thus the ideal $K/J$ in the quotient is nilpotent. Can we remove the exponent? The issue is whether we can delete the forbidden supports in one expression for a polynomial, simultaneously for all the sections.

\begin{samepage}
\begin{question}\label{kerquestion} For the octonionic sign, is $R=J$ for every numerical Arf semigroup? Equivalently, is the restriction map
$$\mathcal A_{S,\det}/J\to\prod_{T\ {\rm maximal\ admissible}}\mathcal A_{S,\det}[T],\qquad f+J\to(\rho_T(f))_T$$
injective, with the $14$ factors the abstract coordinate sections?
\end{question}
\end{samepage}

On each section we have the $2$ matrix substitutions of Proposition~\ref{twisting}. On the forbidden supports we have the marked tests of Section 7. We can ask whether these tests together suffice.

\begin{samepage}
\begin{question}\label{sepquestion} For every $S$ do we have
$$\bigcap_{d\ge1}\ \bigcap_{\rho:\mathcal A_{S,\det}\to M_d(\mathbb C)} \ker\rho=\{0\}$$
when $\rho$ ranges over ordinary matrix points of the octonionic algebra?
\end{question}
\end{samepage}

An affirmative answer to the first question implies one to the second. Indeed any element outside $K$ is detected by Theorem~\ref{rfd}. If $K=R=J$, the remaining nonzero elements are detected by Proposition~\ref{finite}. For the real quotient the uniform size $4$ suffices by Theorem~\ref{optimal}. In the complex case the marked walks lead to finite matrices of increasing size.

\section{Paths and simultaneous deletion}

We now allow any additive submonoid $S$ of $\mathbb N_0$ satisfying the Arf rule. Its complement may be infinite. The proofs of Lemma~\ref{splitzero} and Theorem~\ref{union} use the matching prescription without any finiteness condition on this complement.

Both Questions~\ref{kerquestion} and~\ref{sepquestion} have positive answers. We prove them for all signs. The point is to choose a single label $p$ and a basis compatible with every restriction retaining $p$.

For example, consider the sphere sum at a single edge. Eliminate the term at $p$ by
$$z_p z_p^*=1-\sum_{i\ne p}z_i z_i^*$$
On every section containing $p$ this is still the elimination rule, with the missing terms deleted. A different choice of $p$ on each section would give different normal forms for the same word.

\begin{samepage}
\begin{thm}\label{separation} Let $I$ be finite and nonempty, let $S$ be such an Arf monoid and let $\varepsilon$ be symmetric with value $+1$ on repetitions. Impose \emph{every lift}, including lifts of the identity. In the notation of Section 9,
$$J=R=K$$
Thus the abstract algebra modulo forbidden words embeds in the product of its abstract maximal admissible sections. Writing $\mathcal A=\mathcal A_{S,\varepsilon}$, we have
$$\bigcap_{\rho:\mathcal A\to M_d(\mathbb C)}\ker\rho=\{0\},\qquad \bigcap_{\pi:\mathcal A/J\to M_d(\mathbb C)}\ker\pi=\{0\}$$
over all finite sizes $d$, where $\rho$ is an ordinary representation and $\pi$ a $*$-representation. Ordinary representations may send the $2$ formal orientations to independent matrices. On each word filtration level the $2$ separating dimensions admit bounds depending only on the length and the number of labels. For a numerical Arf semigroup and $N\ge2$ the completed $C^*$-algebra has the separate criterion of Theorem~\ref{rfd}.
\end{thm}
\end{samepage}

\noindent\emph{Proof of Theorem~\ref{separation}.} Write $\mathcal A_\varepsilon=\mathcal A_{S,\varepsilon}$ and $\mathcal A_+=\mathcal A_{S,1}$. We keep admissibility for the prescribed sign even when working with ordinary words. We first prove simultaneous deletion in the ordinary algebra, then transfer it to the signed one. The reduction of a path can take it off the line. The key is to bring it back without losing a single visit of the reduced path.

Fix $p\in I$. In either algebra let $L_p$ be the span of words $w$ such that $\mathrm{supp}(w)\cup\{p\}$ is forbidden. Write $L_p^\varepsilon$ and $L_p^+$ for this span in the signed and ordinary algebras, respectively. They are two-sided $*$-ideals by monotonicity of support. We first show
$$\bigcap_{p\in T,\ T\ {\rm admissible}}\ker\rho_T^+ \ \subseteq\ L_p^+$$
Here $\rho_T^+$ is ordinary restriction. We require a single choice of normal forms for all $T$ in this intersection. No choice of a basis for the signed algebra is assumed.

\medskip\noindent\emph{Paths and the Arf rule.}
We recall the path construction of part VII, Sections 7-9, including the $2$ strip identities needed for the return. In the present problem we must also keep track of the labels and orientations of the visits.

Fix a finite interval of edge heights containing the walks under consideration, starting at cut zero. Order its heights by $i\prec j$ if $j-i\in S-\{0\}$. Distinct heights are incomparable exactly when their distance is a gap. In each subinterval $[h,k]$ with incomparable endpoints, $h$ and $k$ lie in different components of the undirected comparability graph. Indeed, take a shortest path connecting them if one exists. Any $2$ successive jumps in the same direction combine by additivity. Thus the jumps alternate, beginning and ending with an ascent. A single jump is excluded. A shortest jump can be chosen in the interior since the first and last jumps dominate the adjacent ones. If its length is $c$ and the adjacent lengths are $a,b$, then the $3$ jumps combine to one of length $a+b-c\in S-\{0\}$, a contradiction. This argument applies also when the gap set is infinite.

In this section we use ordinary words. Composition of paths is written from left to right. Taking the adjoint reverses a path and adjoints every arrow.

A cut is a vertex of the line, identified with the set of edges to its left. In the line category the objects are cuts. Between consecutive cuts there are $N$ forward arrows and their reverses. Take complex linear combinations of these paths, identifying paths related by the original matching rule.

At each edge impose the sphere relations
$$\sum_i e_i e_i^*=1,\qquad \sum_i e_i^*e_i=1$$
at the appropriate cuts. A cut is also an order ideal, consisting of the heights to its left. The larger category has as objects all order ideals. A step adds an available height or deletes a maximal one. On this graph impose the $2$ displayed relations on each edge, the permutations of same-direction labels in alternating strings on one edge, and commuting squares for $2$ distinct incomparable flips in all orientations. Each square identifies the $2$ routes carrying the same labels on the same heights.

Every line matching holds in the larger category. Indeed, temporarily distinguish occurrences, first keeping the order of visits at each height. Distinct incomparable flips can be interchanged consecutively whenever both orders are needed, because neither changes the other's prerequisites. One can move the next desired letter to the front past the letters preceding it. A letter of comparable distinct height cannot be in the way, by the matching hypothesis. At a fixed height the directions alternate. Labels can be permuted within each run between successive comparable distinct letters by bringing the visits together across incomparable letters. This also handles matchings that change the order among visits to the same height. Indeed, for each comparable distinct occurrence the set of visits to the chosen height preceding it is preserved by the matching. We may therefore first restore their order of occurrence, then permute the labels of each sign within the resulting runs.

To compare the categories during the enlargement we use an elementary matrix observation. Along any fixed path with all possible labels $u_i$ and its starting object $o$, we have $\sum_i u_i u_i^*=1_o$, by successive cancellation. Thus any object connected to a base object $b$ admits a finite family $u_i:o\to b$ with this property. For a second such family $v_j:o'\to b$ we represent an arrow $a:o\to o'$ by the matrix
$$M(a)=(u_i^*a v_j)_{ij},\qquad a=\sum_{i,j}u_i M(a)_{ij}v_j^*$$
where the recovery formula uses $\sum_i u_iu_i^*=1_o$ and $\sum_jv_jv_j^*=1_{o'}$. The image of $M$ is the rectangular corner between the idempotents $(u_i^*u_j)$ and $(v_i^*v_j)$. This argument is purely algebraic. In particular it suffices to test equality of arrows by testing all these base loops.

To pass from cuts to general ideals, we need to interchange excursions past the intermediate edges. We do this by coloring the heights with 2 colors.

Let the exterior edges of an interval be $h,k$, with $h$ colored red and $k$ blue. Color every comparability component in the interval red or blue, with these prescribed choices. Every red height commutes with every blue height. Let $X$ be a labeled excursion across $h$ and back from the cut just after $h$, and let $Y$ be one across $k$ and back from the cut just before $k$. The ascending interior path $W$ between the $2$ cuts has a red label list $a$ and a blue list $b$. Denote it by $W_{a,b}$. A list on an empty set has one choice.

\begin{samepage}
\begin{lem}\label{twocolor} In the line category,
$$XW_{a,b}Y=\sum_{c,d}W_{c,b}Y W_{c,d}^* X W_{a,d}$$
Here $c$ ranges over red lists and $d$ over blue lists.
\end{lem}
\end{samepage}

\begin{proof} Write the interior walk as red and blue runs $A_1B_1\ldots A_sB_s$, permitting an empty first red or last blue run. If the interior is empty the identity is the matching rule. For a prefix $P$ starting at $o$ and a suffix $T$ ending at $o'$ the insertions at the left and right are
$$1_o=\sum_P PP^*,\qquad 1_{o'}=\sum_T T^*T$$
where the sums range over the labelings. In both sums the $2$ occurrences of each edge have one common dummy label.

On the left-hand side concatenate, from left to right before the original word, the prefix excursions ending just after $A_i$ for $i=1,\ldots,s$ in increasing order. Append the suffix excursions starting just before $B_i$ for $i=1,\ldots,s$, again in increasing order. On the right-hand side insert the prefixes ending after $B_i$ for $1\le i<s$ and append the suffixes beginning before $A_i$ for $2\le i\le s$ in increasing order.

Project onto red letters. The first $s-1$ prefix excursions agree, and the final red prefix on the left is exactly the red part of $W_{c,b}Y W_{c,d}^*$ on the right. The red suffixes agree with one empty excursion omitted. The red part of $W_{a,b}$ matches that of $W_{a,d}$. On blue letters the first prefix on the left is empty and the others agree in order. The first blue suffix on the left is the blue part of $W_{c,d}^*XW_{a,d}$, and the remaining suffixes agree. The blue part of $W_{a,b}$ matches that of $W_{c,b}$. This pairs the dummy indices bijectively, separately for each color. The projected words agree, so matching in their projected orders uses only crossings between colors. Summing gives the identity.
\end{proof}

\medskip\noindent\emph{Faithfulness of the enlargement.}

\begin{samepage}
\begin{lem}\label{embedding} Let $F$ send each cut to its order ideal and each labeled step to the corresponding flip. For every pair of cuts $o,o'$ the map
$$F:\mathrm{Hom}_{\rm line}(o,o')\to\mathrm{Hom}_{\rm ideals}(F(o),F(o'))$$
is injective. Thus equality of paths between cuts can be tested after adjoining all the ideals.
\end{lem}
\end{samepage}

\begin{proof} An inversion of an ideal is a missing height $h$ below a present height $k$ in the linear order. Start with the cuts. Add ideals in order of increasing largest inversion width $k-h$. At positive width the extremal inversion is unique, given by the first missing and the last present height. For a fixed such pair add its entire set of ideals at once, imposing the edge and square relations as they become available. A step from any new ideal that changes an exterior height would create a wider inversion. Thus each new edge, and each newly completed square, is entirely in the interval with exterior heights fixed. For squares, a flip of any exterior coordinate must already occur on one of the $2$ edges at the new vertex. Different pairs of equal width therefore do not interfere.

Within this interval the ideals form a product of the ideals of the red and blue posets, denoted by $\mathcal R,\mathcal B$. We use the same symbols for their path categories with edge and square relations. A product of such categories has tensor products of arrow spaces, since all steps of the $2$ colors can be sorted by squares. The inverse sends a path to the tensor of its $2$ projected paths and extends linearly. A summed edge relation then holds in its own factor while the other factor is unchanged. Before this stage we have the $2$ strips
$$(\mathcal R_+\times\mathcal B)\ \cup\ (\mathcal R\times\mathcal B_-)$$
where $+$ means that $h$ is present and $-$ that $k$ is absent. All vertices in these strips have smaller inversion width. The strips each carry the product relations, and agree on their intersection. We need to ensure that their actions already commute where the missing part would require it.

Take as base $b_0$ the red ideal $\{h\}$ and the blue ideal consisting of all blue heights except $k$. Work in the endomorphism algebra at $b_0$ of the category constructed so far. The red and blue loop algebras there are the images of the full red and blue categories along the respective strips. Write $A_R,A_B$ for these images and $A_R^+,A_B^-$ for the images of loops staying in $\mathcal R_+,\mathcal B_-$ respectively. The strip relations give
$$[A_R^+,A_B]=[A_R,A_B^-]=0$$
and we need $[A_R,A_B]=0$. The full red loop algebra $A_R$ is generated by $A_R^+$ and the elementary $h$ excursions at $b_0$. Indeed during a portion with $h$ absent, each red step has height incomparable with $h$, as $h$ is minimal and its successors require it. Move the initial deletion of $h$ through that portion by squares. The resulting deletion and addition form an excursion that slides back through the portion, with labels unchanged, to its start. At any such start, all red heights other than $h$ present there are incomparable with $h$. Use the paths adding them from $\{h\}$ and their reverses as a family resolving the identity, and slide the excursion along these paths to the base. Explicitly, if $X'$ is this excursion and $X_0$ its version at the base, we have
$$UX'=X_0U,\qquad X'=\sum_U U^*X_0U$$
where the sum runs over the labelings of an ascending path to the site. Within a surrounding loop the $2$ factors around $X_0$ are therefore restricted loops. The dual argument applies to blue excursions across $k$ since $k$ is maximal.

It remains to commute these $2$ elementary excursions $X_0,Y_0$ at $b_0$. Let $B_b$ go from the cut just after $h$ to $b_0$ by adding the interior blue heights, and $A_a$ from $b_0$ to the cut just before $k$ by adding the interior red ones. Within the existing strips $W_{a,b}=B_b A_a$, since $h$ stays present and $k$ absent. The same squares give $X B_b=B_b X_0$ and $A_a Y=Y_0 A_a$. By Lemma~\ref{twocolor} we get
$$B_b X_0Y_0 A_a =\sum_{c,d} B_b Y_0 A_c A_c^* B_d^* B_d X_0 A_a = B_b Y_0 X_0 A_a$$
Multiply by $B_b^*$ on the left and $A_a^*$ on the right and sum. This proves the required commutation.

For precision, this suffices to preserve every old arrow, even when there are paths outside the interval. Let $b_0=(b_R,b_B)$ and let $\rho_R,\rho_B$ be the $2$ loop maps into the old base algebra $A_0$. Their commutation gives a homomorphism
$$\mathrm{End}_{\mathcal R}(b_R)\otimes\mathrm{End}_{\mathcal B}(b_B)\to A_0,\qquad x\otimes y\to \rho_R(x)\rho_B(y)$$
on the tensor product of the $2$ base loop algebras. For each object of the rectangle take families to the base separately in each color, keeping $h$ present and $k$ absent whenever applicable. Their products give matrix idempotents over this tensor product. Map the rectangular matrices of all arrows by the loop homomorphism entrywise. On an old object the resulting idempotent is the matrix of its existing family, since both paths to the base lie in its strip. On old edges in either strip the entries agree by the product rule in that strip. Identify old idempotents with their original objects via the displayed recovery formula, and retain the new ones as formal direct summands of finite sums of the base. Outside the rectangle use the identity on old objects and arrows. This defines a representation of the enlarged category in the additive idempotent completion of the old one, acting identically on the old category. The completion preserves old arrow spaces. Since the original line matchings are kept throughout, induction proves the assertion.
\end{proof}

\medskip\noindent\emph{A basis compatible with deletion.}
Represent an element by a finite polynomial. For each displacement, read the coefficient in the graph product of the algebras
$$D_h=\mathbb C[u_i,v_i\mid i\in I]\big/\big(\textstyle\sum_i u_i v_i-1\big)$$
at the heights $h$ of the interval. By graph product we mean the free product with common identity, imposing commutation between algebras at incomparable heights. This is the algebraic form of the construction studied by Caspers and Fima \cite{cf}. A step across $h$ with label $i$ contributes $u_i$ or $v_i$ at $h$ according to its direction. The involution interchanges $u_i,v_i$. To see that zero after restriction forces every restricted coefficient to vanish, use the bilateral shift with these graph-product entries. The only possible nonzero entries in row $n$ are
$$(z_i)_{n,n+1}=u_i(n),\qquad (z_i^*)_{n,n-1}=v_i(n-1)$$
for the forward and reverse steps respectively. At unused heights put $u_p=v_p=1$ and the other variables zero. The $2$ edge sums hold at every row. Matching relations hold because comparable distinct heights retain their order, and the local algebra is commutative. The row at zero reads the coefficients in distinct columns. This is an algebraic argument with row- and column-finite matrices. Cutting the shift off at the endpoints would not justify it.

Give $u_i,v_i$ degrees $1,-1$. At each height choose the monomials avoiding $u_pv_p$, including $1$, by division with leading monomial $u_pv_p$. Take the nonconstant monomials as the letters at that height.

A tensor is reduced if successive slots of any one height are separated by a slot of a distinct comparable height. We identify tensors under swaps of consecutive incomparable slots. Over a field, unital algebras with bases consisting of $1$ and other vectors have the usual reduced-tensor basis in a graph product. Take the vector space on reduced tensors modulo swaps of commuting vertices. A vertex can be moved to the front in at most one slot. Splitting off that slot, with $1$ for its absence, identifies this space with the vertex algebra tensored with the space of words having no movable initial slot of that vertex. Act by left multiplication on the first factor. Adjacent vertices can be split off simultaneously, so their actions commute. Reduced words applied to the empty tensor give the stated basis. Merging slots proves spanning.

The same leading term works after every restriction retaining $p$. Each reduced tensor therefore vanishes or remains a distinct reduced basis tensor. In particular, a surviving nonconstant slot never becomes a scalar and different surviving tensors never coalesce.

Now suppose the ordinary polynomial belongs to every $\ker\rho_T^+$ under consideration. For a fixed displacement write the coefficient as $\sum_\tau a_\tau\tau$, collecting equal reduced tensors up to swaps. Then
$$a_\tau\ne0\quad\Longrightarrow\quad\mathrm{supp}(\tau)\not\subseteq T\qquad(p\in T,\ T\text{ admissible})$$
since otherwise the coefficient would survive the restriction to $T$. The empty tensor also passes every such test and so has zero coefficient. This argument applies entry by entry to matrix coefficients.

Each path in the ideal category maps to the graph product by reading its edge variables. The local equations and commuting squares are respected. We explain why the expansion lifts back. A merger moves only across incomparable blocks and hence lifts to commuting squares. At a single height the starting ideal and the $2$ endpoints prescribe an alternating string of local degree $0,1$ or $-1$. To implement the local relation, sort the $2$ directions separately. Whenever a monomial contains $u_pv_p$, arrange this pair consecutively, in the orientation dictated by the starting ideal. Use the edge sum at that endpoint to make the substitution
$$u_pv_p=1-\sum_{i\ne p}u_i v_i$$
in the orientation corresponding to this return. Every resulting term has the same endpoints, and iteration removes all factors $u_pv_p$. A scalar may be removed only at a return. Thus each tensor that remains has a path representative with its recorded occurrences, and different permitted orders of its blocks give equal arrows. In particular the graph map on each space of arrows between fixed ideals is injective. Indeed one expands each path by these moves until its height string is reduced. Each merger lowers the number of blocks, and an alternating string with the given local monomial is unique up to the same-direction permutations once its initial ideal is fixed. The remaining freedom of order lifts to squares. Thus zero graph coefficients imply a zero combination of arrows.

The support argument uses the labels of the \emph{reduced tensor}. Polynomial reduction can remove labels of the input word.

\medskip\noindent\emph{A terminating return.}
Measure a finite path by its largest inversion width and the number of vertices at that width, in lexicographic order. Suppose the width is positive. Isolate a maximal segment $D:x\to y$ whose interior has that width and whose endpoints have smaller width. The first absent height $h$ and last present height $k$ are fixed throughout the interior, since a single flip changing either extreme would change the width. A flip outside $[h,k]$ would raise the width. The shortest path argument above puts $h,k$ in different comparability components. Color these red and blue, respectively, assigning the remaining components either color.

Use the base $b=(\{h\},B-\{k\})$ in the rectangle, where $B$ is the set of blue heights. Take all labelings of fixed old paths $U:x\to b$, $V:y\to b$ in their respective old strips. Composition is left to right. The edge sums give
$$\sum_U UU^*=1_x,\qquad\sum_V VV^*=1_y,\qquad D=\sum_{U,V} U\,(U^*DV)\,V^*$$
Sort the loop at $b$ into its red loop followed by its blue loop. The red loop keeps $k$ absent. The blue loop keeps $h$ present. All vertices of the replacement are old in this rectangle. The measure strictly decreases in each summand, even if length increases. Square exchanges preserve each original occurrence with its height, label and orientation. The added visits can only enlarge support. For parity-sensitive uses record the starting cut of a forward visit at $h$ as $h$ and that of a reverse visit as $h+1$, modulo $2$. Position in an intermediate ideal path need not have that parity.

Apply Lemma~\ref{embedding} to the resulting equality between linear combinations of paths on the line. The $2$ loop homomorphisms in its proof need not separately be injective. It is the recovery on old arrows that permits this step. Forgetting the initial cut gives equality in $\mathcal A_+$. Every returned word still fails all the tests through $p$, since the return only adds visits to the chosen reduced tensor. We have proved
$$\bigcap_{p\in T,\ T\ {\rm admissible}}\ker\rho_T^+\ \subseteq\ L_p^+$$
for the chosen label $p$. The reverse inclusion is immediate. Every word in the defining span of $L_p^+$ has a letter outside each admissible set containing $p$.

\medskip\noindent\emph{Keeping the parity of the labels.}
Record $2$ label sets for a graph tensor. For the $2$ orientations at height $h$ use the rule
$$\delta(u_i(h))=h\bmod 2,\qquad \delta(v_i(h))=(h+1)\bmod 2$$
placing label $i$ in the first set for $\delta=0$ and in the second for $\delta=1$. On line paths starting at zero these are the labels at odd and at even positions respectively. This convention survives passage through an ideal square, where time parity alone would give an incorrect answer.

For any $A,B$ containing $p$, specialize by retaining the first-set variables in $A$ and the second-set variables in $B$, killing the others. The local relation is now
$$\sum_{i\in A\cap B}u_i v_i=1$$
with both orientations for $i$ in the intersection and only the retained variables elsewhere. The same leading monomial works. Every reduced tensor either vanishes or stays a distinct basis tensor. Consequently if a polynomial on the line has zero graph image after each specialization in a family of such pairs, it is a sum of line words whose $2$ recorded sets fit \emph{none} of the pairs. Indeed every surviving tensor of its full expansion has this property, and the return procedure only enlarges the $2$ sets. This argument applies entrywise to matrix coefficients. Forgetting the initial cut gives an equality in the ordinary abstract algebra.

The strip identities on truncated profiles are checked by \texttt{check\_return.py}.

\medskip\noindent\emph{Ordinary faithfulness and finite tests.}
The graph product embedding for $N\ge2$ is also obtained in \cite[Theorem 10.4]{vanishing} by using a skew Laurent algebra. We include the finite test from part VII to keep track of the dimension as $S$ varies. For a nonzero ordinary polynomial of length at most $l\geq1$, at least one component of fixed displacement is nonzero in the abstract algebra. As forgetting the initial cut respects the defining relations, its arrow between cuts is nonzero. By Lemma~\ref{embedding} and the graph calculation its coefficient is nonzero.

In each local algebra $D_h$ the complex unit sphere, with $v_i=\bar u_i$, separates polynomials. In real coordinates the single defining polynomial is the sum of the $2N$ squares minus $1$. Divide by this polynomial in the last coordinate. A remainder of degree at most $1$ in that coordinate vanishing at both square roots over the open unit ball has both coefficients zero. The change between real coordinates and the formal pair $u,v$ is invertible over $\mathbb C$.

We adapt the finite separation argument of \cite{curve}. Take all ordinary words of length at most $l$ at once and the $2l$ heights from $-l$ to $l-1$. At each height choose finitely many complex unit vectors on which evaluation is injective on the coordinate polynomials of degree at most $l$. For the local polynomials $V_l$ of degree at most $l$ we can choose an injective map
$$V_l\to\mathbb C^a,\qquad f\to(f(\xi_1),\ldots,f(\xi_a)),\qquad a\le\binom{2N+l}{l}$$
since adjoining a point where a surviving polynomial is nonzero decreases the dimension of the kernel. Choose local bases containing $1$ and adapted to the degree filtration. All blocks arising by reduction of our words lie in these finite spaces, since merging adds at most the $2$ degrees. Their evaluation images extend to bases containing $1$ of the finite function algebras. The reduced tensors therefore stay independent under specialization. Here one may use any linear complement of the constants in the reduced tensor argument, by splitting off the initial slot algebraically and acting by left multiplication.

By finite Fourier inversion the functions on $a$ points form the group $*$-algebra of a cyclic group of order $a$. The graph product of the finite function algebras is the group algebra of the graph product of these cyclic groups, by the presentations. Residual finiteness follows from Green's theorem \cite{green}, see also Berlai and Ferov \cite[Corollary 4.5]{bf}. For the resulting group $\Gamma$ and the finite union $F$ of the group supports of the evaluated words, take a quotient
$$\varphi:\Gamma\to H,\qquad \#H<\infty,\qquad \ker\varphi\cap F^{-1}F\subseteq\{1\}$$
by combining separating quotients for the finitely many pairs in $F$. Its regular representation gives finite matrix coefficients preserving all linear dependencies and independencies of the graph images.

To make the shift finite we need only protect the positive differences of heights at which commutation is \emph{not} imposed. Write $D=S\cap[1,2l-1]$ and choose the even period
$$
P=\begin{cases}
  4l+2,&D=\emptyset,\\
2\big((l+1)\min D+\sum_{a\in D}a\big),&D\ne\emptyset \end{cases}
$$
Then $P>2l$. If $a\in D$, both $P$ and $P-a$ belong to $S$, so every positive distance congruent to $\pm a$ modulo $P$ belongs to $S$. Repeat the interval matrices with this period and fill unused heights by a fixed scalar sphere point. Distinct copies of one height commute because its local family is commutative. Thus every pair at a gap commutes, including across periods. The cyclic shift now gives a $*$-point, and the columns at row zero still distinguish every displacement from $-l$ to $l$.

Only finitely many patterns $D$ occur. The local evaluations can be fixed for $N,l$, and each pattern needs just one finite quotient and one period. Taking the largest resulting dimension proves uniformity.

Consequently the ordinary abstract algebra has a single finite dimensional $*$-representation injective on the indicated word space. In particular its map into the compact algebra is faithful.

\section{Untwisting and ordinary matrices}

We continue the proof of Theorem~\ref{separation}. First consider the sections through one label. The point of keeping that label is that it fixes a common rule for untwisting these sections.

Set $b_{ij}=\varepsilon_{ipj}$ for all $i,j$. Take self-adjoint involutions $\Gamma_i$ satisfying $\Gamma_i\Gamma_j=b_{ij}\Gamma_j\Gamma_i$, with $\Gamma_p=1$, as in Lemma~\ref{gamma}. For a family of retained pairs closed under exchange of $A$ and $B$ let $L$ be the span of words fitting no pair. It is a two-sided $*$-ideal since adding a prefix or adjointing can only enlarge and possibly exchange the $2$ sets. Use families on which every allowed parity triple satisfies
$$\varepsilon_{ijk}=b_{ij}b_{ik}b_{jk}$$
A matching preserves the $2$ position sets. Each step of a lift reverses $3$ consecutive letters. The displayed rule therefore applies throughout any lift of a surviving word. In the quotient by $L$, the substitutions from signed to ordinary and back, tensoring each generator with $\Gamma_i$ and then $\bar\Gamma_i$, give injective maps as in Section 3. Indeed the sphere sums are unchanged. For matrices of size $m$, unitarity gives
$$(\bar\Gamma_i\otimes\Gamma_i)\Omega=\Omega,\qquad \Omega=\frac1{\sqrt m}\sum_{a=1}^m e_a\otimes e_a$$
for every $i$. Compression of the composite at $\Omega$ thus gives the identity on each word and hence on the quotient. These are maps of quotients, since $b$ need not untwist the original sign on all of $I$.

\medskip\noindent\emph{The $3$ ideals.}
Use the pairs $(T,T)$ for admissible $T$ containing $p$. The 4-sign condition gives the reversal rule above. In either algebra the ideal $L$ is now exactly $L_p$ of Section 10, because a word fits such a pair if and only if its support together with $p$ is admissible.

Take $f\in R$ and apply the forward substitution to a word representative of $f$. On every such $T$ the restricted signed polynomial is zero, by extension to a maximal admissible set. Restriction of the substituted representative agrees with substitution after restriction, since both operations kill the same letters and use the same matrices for the remaining ones. Thus every ordinary matrix entry belongs to $\ker\rho_T^+$ for every $T$ through $p$. For the substituted matrix $F$ simultaneous deletion gives
$$F_{ij}\in\bigcap_{p\in T,\ T\ {\rm admissible}}\ker\rho_T^+\ \subseteq\ L_p^+$$
for every $i,j$. Applying the reverse substitution and compressing gives $f\in L_p^\varepsilon$.

In particular $f$ is a sum of words $w$ with $\mathrm{supp}(w)\cup\{p\}$ forbidden. After prefixing $z_pz_p^*$ each term belongs to $J$. The decomposition of $f$ may depend on $p$, but the element $f$ does not. Therefore
$$f=\sum_{p\in I}z_pz_p^* f\in J$$
This proves $R\subseteq J$ directly. Conversely, restriction kills every forbidden word, so $J\subseteq R$. The compact union of Theorem~\ref{union} gives $R\subseteq K$. For $f\in K$, the compact restriction of $f$ to every maximal admissible section is zero. The ordinary faithfulness argument of Section 10 and Proposition~\ref{twisting} make the abstract map to the compact algebra faithful on each of these sections. This gives $K\subseteq R$, hence
$$J=R=K$$
in the abstract signed algebra.

For fixed $l$ apply the common finite $*$-point of Section 10 on each maximal admissible section after the forward substitution. It acts injectively entrywise on the resulting polynomial space since the substitution preserves length. The finite direct sum over these sections gives a uniform test modulo $J$, as the number of sections and the size of the matrices of Lemma~\ref{gamma} are bounded in terms of $N$.

\medskip\noindent\emph{Separation before quotienting.}

For ordinary matrix separation the sets of labels on odd and even positions may differ. Take every $A,B$ containing $p$ such that
$$q(a,b,c,d)=1\quad(a,c\in A,\ b,d\in B)$$
This family is symmetric under exchange. A triple of types $A,B,A$ becomes an allowed quadruple by taking $d=p$ and likewise for $B,A,B$. This proves the required reversal rule with the same $b$.

Suppose a polynomial $f$ vanishes at every finite dimensional ordinary matrix representation. Choose a word representative as above. For each such pair its matrix-valued ordinary substitution must have zero specialized graph image at row zero, in each displacement. Here are the details that supply the finite witnesses.

\par\smallskip\noindent At every height the specialized commutative algebra is reduced. The polynomial $u_p v_p+\sum_{i\ne p,\ i\in A\cap B}u_i v_i-1$ is primitive and linear in $v_p$ over a polynomial ring in the other variables, hence irreducible. Finitely many complex evaluations suffice to be injective on any prescribed finite-dimensional subspace, by point separation followed by a drop in dimension. Use the span of 1 and all local basis factors in a putative nonzero graph coefficient. Extend the resulting independent vectors to a basis containing 1 at each vertex. The reduced-tensor argument shows that the coefficient stays nonzero in the graph product of these finite function algebras.
\par\smallskip\noindent Each finite function algebra is a complex group algebra of a finite cyclic group by Fourier inversion. Their graph product is the group algebra of the graph product of these groups. Again this group is residually finite by \cite{green,bf}. A finite quotient injective on the finite group-ring support and its regular representation give matrices preserving the chosen nonzero coefficient. This works on a single nonzero entry of a matrix-valued coefficient.
\par\smallskip\noindent For words of length at most $l\ge1$ use heights $-l,\ldots,l-1$ and the even period $P$ constructed in Section 10. Indeed $P>2l$, and for each positive noncommuting distance $a$ in this interval every positive translate of $\pm a$ modulo $P$ lies in $S$. On unused edges use $u_p=v_p=1$ and all other variables zero. Use the blocks
$$\rho(z_i)_{n,n+1}=u_i(n)\otimes\Gamma_i,\qquad \rho(z_i^*)_{n,n-1}=v_i(n-1)\otimes\Gamma_i$$
with indices taken modulo $P$ and all other blocks zero. The local relation gives both sphere sums. For any starting row the surviving labels alternate between $A$ and $B$, possibly exchanged. A matching preserves absolute oriented heights after translating the start. Equal heights commute locally and gaps commute across vertices, including across padding. The factors $\Gamma_i$ supply exactly the sign along every lift. If a label is excluded then both products vanish. These are ordinary representations with the $2$ orientations specified independently, and the row at zero detects the coefficient. This contradicts the hypothesis.

Apply the return for $2$ sets of Section 10 and the quotient substitutions above. For each $p$, this expresses $f$ as a sum of words whose odd and even supports, after adjoining $p$ to both, violate the displayed quadruple condition. The prefixed word $z_p z_p^*w$ now has $p$ on both parities. Lemma~\ref{splitzero} gives
$$z_p z_p^*w=0,\qquad z_p z_p^*f=0,\qquad f=\sum_{p\in I}z_p z_p^*f=0$$
as required. For the octonionic sign and numerical $S$ we can alternatively combine the equality $K=J$, the existing finite marked tests in Section 7 and the section tests in Section 5.

For the uniform assertion make each choice of finite evaluations and group quotient simultaneously on the finite list of words through length $l$. Take a direct sum over $p$ and its allowed pairs. There are only finitely many signs and subsets $S\cap[1,2l-1]$ at fixed $N,l$, and these data suffice for every construction including the period. This gives a bound independent of all other gaps. \hfill$\square$

For the octonions we can now identify the new relations in the kernel itself.

\begin{samepage}
\begin{cor}\label{newcharge} For every numerical Arf semigroup and the octonionic sign,
$$K\cap F_4=0,\qquad K\cap F_5=J(5),\qquad K_{2r}=K_{2r-1}\quad(r\ge1)$$
For each $n\ge1$ a basis of the image of $K\cap F_n$ modulo $K_{n-1}$ in charge $s$ is given by the distinct marked data of length $n$ and endpoint $s$ with $\mu(M)=n$.
\end{cor}
\end{samepage}

\begin{proof} By Theorem~\ref{separation} we have $K=J$, hence $K_n=J_n$. Apply Theorem~\ref{blocklength}, observing that a spanning block needs at least $3$ marks and $2$ connectors. In particular Corollary~\ref{gaptest} tests membership in $K_{2d+1}$ itself.
\end{proof}

\section{Computational checks}

The programs are available on the authors' GitHub pages. Run \texttt{python3 -B check.py} with Python 3.10 or later and assertions enabled. Only the standard library is needed. Compare the output with \texttt{verified.txt}.

The program \texttt{ranks.py} compares the costs of partitions and covers in Corollary~\ref{rankcover} for every support and all $1024$ signs on $5$ labels. For the full set $I$ the counts are
$$\#\{\varepsilon:d_{\min}(I)=1\}=1,\quad \#\{\varepsilon:d_{\min}(I)=2\}=1022,\quad \#\{\varepsilon:d_{\min}(I)=3\}=1$$
accounting for all $1024$ choices. The program also checks the negative sign on distinct triples through $9$ labels and the octonionic example.

The accompanying program \texttt{checks.py} checks the $14$ maximal admissible sets and $28$ maximal pairs, the counts in Section 2 through length $10$, the signs in $10445$ parity orbits through length $6$, and the $112$ real quintic witnesses. The program \texttt{marked.py} compares the marked lists with both matchings of the $2$ occurrences of $p$ for all $18336$ pairs of distinct $5$-step words at a fixed bad set and $p$. It tests all $16$ subsets of possible positive distances up to $4$. The program \texttt{odd.py} checks the cyclic models and subset inversion of Section 6 through degree $17$. For example, writing $a_n$ for the number of minimal forbidden positive words of degree $n$, direct enumeration gives
$$(a_5,a_7,a_9)=(672,2016,4704)$$
in agreement with $a_{2r+1}=672(2^{r-1}-1)$ at $r=2,3,4$.

The additional program \texttt{check\_return.py} tests the return to the line on $127$ truncated Arf profiles through $10$ heights. It checks $12767$ new vertices, $69044$ incidences, $25534$ projections, $25534$ strip paths and $48896$ reversal identities on $4$ labels. Independently, \texttt{sections.py} checks the comparability components and Lemma~\ref{twocolor} for $62$ truncated Arf monoids and $3095$ colorings through distance $11$. It also recovers the dimensions of Section 2 and the quintic numbers. The program \texttt{charges.py} computes the new relations in degrees $5,7$ by absolute charge.

Finally \texttt{ideals.py} compares the $2$ sides of Theorem~\ref{separation} on $4$ labels. The tests use signs $-+++$ and $+---$ on distinct triples and the ordinary sign as a control. Fix the multidegree, counting occurrences of $z_i$ minus those of $z_i^*$ for each $i$. Use words through length $L$ and impose the sphere and matching relations through a cutoff $M\ge L$. Killing the forbidden words as well gives a second calculation.

Use exact integer elimination, with the longer words first. After eliminating all lengths above $L$, the remaining rows are precisely the available linear consequences on the shorter words, up to span. This gives upper bounds $u,v$ before and after killing the forbidden words. In the opposite direction the rank $w$ modulo $2147483629$ in the graph products on the maximal sections is a lower bound for the image dimension. In a fixed multidegree the matrix factors from untwisting agree up to sign, since all multiplicities are fixed modulo $2$. Thus we have
$$w\le\dim(\text{section image})\le\dim(\text{piece modulo }J)\le v$$
For example, at multidegree $(1,1,1,0)$ and $L=M=7$ both choices of the bad sign give
$$
\begin{array}{|c|rrr|}\hline
G&u&v&w\\ \hline
\emptyset&2514&2313&2313\\
\{1\},\ \{1,2\},\ \{1,3\},\ 2\mathbb N_0+1&1746&1617&1617\\ \hline
\end{array}
$$
In all $100$ tests we get $v=w$. Thus $v$ gives the exact quotient dimension on each tested piece, while $u$ remains an upper bound.

\begingroup
\linespread{1}\small\raggedright

\endgroup

\medskip
\noindent
\begin{minipage}{\linewidth}
\noindent TB: Researcher, Cergy. \href{https://github.com/teobanica}{github.com/teobanica}, \href{mailto:teo.banica@gmail.com}{teo.banica@gmail.com}\\
SPM: Researcher, Medellin. \href{https://github.com/sapinedamo}{github.com/sapinedamo}, \href{mailto:sapinedamoscience@gmail.com}{sapinedamoscience@gmail.com}
\end{minipage}
\end{document}